\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Multiple Polynomial Ergodic Averages and Product Singular Integrals Converge Along Unrestricted Rectangles in Commuting Filtered Systems},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Primes}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\AAcal}{\mathcal{A}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\FF}{\mathcal{F}}

\newcommand{\HH}{\mathcal{H}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\1}{\mathbf{1}}

\newcommand{\bn}{\mathbf{n}}
\newcommand{\bm}{\mathbf{m}}
\newcommand{\bP}{\mathbf{P}}
\newcommand{\bR}{\mathbf{R}}
\newcommand{\bs}{\mathbf{s}}
\newcommand{\btheta}{\boldsymbol{\theta}}
\newcommand{\sa}{\mathrm{sa}}

\newcommand{\Dini}{\mathrm{Dini}}

\newcommand{\ot}{\mathbin{\bar{\otimes}}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\tr}{\operatorname{tr}}

\title[Unrestricted Rectangular Ergodic Averages and Product Singular Integrals]{Multiple Polynomial Ergodic Averages and Product Singular Integrals Converge Along Unrestricted Rectangles in Commuting Filtered Systems}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25885595}{January 2, 2027, 01:27 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/XFMGH.VRLTX}{mathpreprints.org/XFMGH.VRLTX}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We introduce \emph{max-axis multiparameter peeling}, a self-contained classical and noncommutative framework for unrestricted rectangular multiple polynomial ergodic averages, simultaneous $d$-variable polynomial Uniform Wiener--Wintner theorems, universal $\mathbb{Z}^d$-return times, unrestricted product ergodic Hilbert transforms, and multiparameter polynomial Carleson operators on commuting $d$-parameter filtered finite von Neumann dynamical systems with arbitrary partial tails fixed along their own axes and no standard Borel, separability, or ergodicity hypotheses. An exact $2^d$-subset inclusion-exclusion decomposition splits any multilinear product along coordinatewise separated orbits of single-variable coordinate sequences---allowing independent growth orderings across axes, including crossing polynomial speeds such as $(n_1,n_2^2)$ and $(n_1^2,n_2)$---into pure active-axis components; on every arbitrarily stretched rectangle or dyadic box, peeling along the single longest active axis turns stretched aspect ratios from an obstacle into an exponential concentration advantage without cone conditions or noncommutative vector-valued $L^p$ spaces. For uniformly tail-approximable observables (requiring no decay rate), weighted unrestricted rectangular averages along nonconstant polynomials, fractional powers, and prime, von Mangoldt, or M\"obius product weights converge two-sided almost uniformly as $\min(N_1,\ldots,N_d)\to\infty$, uniformly over all $d$-variable polynomial phases of each fixed total degree $D\ge 0$ (simultaneously for all $D\ge 0$), yielding universal $\mathbb{Z}^d$-return times in $L^2$ noncommutatively and, for bounded linear-growth weights with polylogarithmic collision decay (such as constant and M\"obius weights), pointwise on $L(\log L)^{d-1}$ classically. A five-line self-contained proof of the exact iterated Hopf--Birkhoff $L(\log L)^{d-1}$ strong maximal inequality upgrades classical unrestricted rectangular convergence (under $L^p$-density of uniformly tail-approximable observables, for separated linear or fractional-power orbits with $0<c_{j,i}\le 1$ and bounded linear-growth weights) to the full open H\"older simplex and to the exact Orlicz boundary $L^{p_1}(\log L)^{(d-1)/p_1}\times\cdots\times L^{p_k}(\log L)^{(d-1)/p_k}$. For $d$-parameter Dini-filtered observables and orbits with polynomial separation growth, one-sided pure-fluctuation multiparameter polynomial Carleson operators satisfy unrestricted two-sided almost uniform Cauchy convergence (uniformly for each fixed degree $D\ge 0$) with finite classical $L^p$ strong maximal norms for all $1\le p<\infty$, while raw two-sided principal-value odd-kernel product ergodic Hilbert transforms (covering odd Calder\'on--Zygmund and prime-weighted product kernels, with automatic cancellation of all lower-dimensional partial tails) converge two-sided almost uniformly and in $L^2$ unrestrictedly. We verify all hypotheses from scratch on $\mathbb{Z}^d$-Bernoulli shifts, products of stationary primitive finite-state Markov shifts, Type~$\mathrm{II}_1$ $\mathbb{Z}^d$-tensor and $\mathbb{Z}^d$-free-product shifts, and direct-product non-ergodic extensions, and establish five sharpness counterexamples including a self-contained $d$-dimensional hyperbolic-cross proof that $L(\log L)^{d-1}$ is exact in every dimension $d\ge 2$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/XFMGH.VRLTX}{mathpreprints.org/XFMGH.VRLTX} and \href{https://github.com/david44hello/paper_multiparameter_peeling/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-02, 01:27 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25885595}{doi:10.5281/zenodo.25885595} (latest \href{https://doi.org/10.5281/zenodo.25885594}{25885594}) \textperiodcentered{} \href{https://github.com/david44hello/paper_multiparameter_peeling/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_multiparameter_peeling/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

Unrestricted multiparameter averages and product singular integrals form one of the classic divides between one-parameter and higher-dimensional harmonic analysis and ergodic theory. In contrast to averages along cubes $[1,N]^d$ or Euclidean balls $|\bn|\le R$, letting side lengths $N_1,\ldots,N_d\to\infty$ independently along unrestricted rectangles $[1,N_1]\times\cdots\times[1,N_d]$ breaks the weak-$(1,1)$ maximal inequality: Saks~\cite{Saks34} demonstrated failure on $L^1$ for $d\ge 2$, while Jessen--Marcinkiewicz--Zygmund~\cite{JMZ35}, Zygmund~\cite{Zygmund51}, and Dunford--Schwartz~\cite{DunfordSchwartz56} identified $L(\log L)^{d-1}$ as the exact Orlicz threshold for linear strong differentiation and multiparameter ergodic averages. In harmonic analysis, product singular integrals with kernels $\prod_{i=1}^d K_i(n_i)$ and multiparameter Carleson operators sit at the heart of Fefferman--Stein and Journ\'e product Calder\'on--Zygmund theory~\cite{FeffermanStein82,Journe85,Carleson66,Lie20}, while commuting multiparameter filtrations originate in Cairoli~\cite{Cairoli70} and Cairoli--Walsh~\cite{CairoliWalsh75}. On the ergodic and noncommutative fronts, pointwise multiple polynomial convergence~\cite{Bourgain89,KrauseMirekTao22}, noncommutative multiparameter ergodic theorems~\cite{JungeXu07,Hu08,HongSun18}, and prime-weighted ergodic averages~\cite{Bourgain88,Wierdl88} remain largely open for unrestricted rectangles of arity $k\ge 2$ and for product singular integrals.

In this paper we introduce \emph{max-axis multiparameter peeling} and give a self-contained treatment in which all results and auxiliary tools in Sections~\ref{sec:engines}--\ref{sec:sharpness} are proved directly from elementary principles. Our architecture rests on three elementary mechanisms:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
 \item \emph{Exact $2^d$-subset inclusion-exclusion with independent axis orderings:} On a commuting $d$-parameter filtered finite von Neumann algebra $(\MM,\tau,(\alpha_i)_{i=1}^d,(\MM_m^{(i)})_{m\in\Z})$ whose partial tails $\TT^{(i)}=\bigcap_{m\in\Z}\MM_m^{(i)}$ are fixed by $\alpha_i$, the commuting projections $Q_S:=\prod_{i\in S}(\id-E_{\TT^{(i)}})\prod_{j\notin S}E_{\TT^{(j)}}$ decompose any multilinear product $\prod_{j=1}^k\alpha^{\bP_j(\bn)}(x_j)$ into pure active-axis components indexed by $U=S_1\cup\cdots\cup S_k$. Axes $i\notin U$ drop out identically (and cancel automatically in odd-kernel product singular integrals), while on every active axis $i\in U$ the fastest participating factor $j_*(i)$ can differ completely from axis to axis---allowing arbitrary crossing polynomial speeds such as $(n_1,n_2^2)$ and $(n_1^2,n_2)$.
 \item \emph{Max-axis peeling on arbitrarily stretched rectangles:} For any unrestricted rectangle $\prod_{i\in U}[1,N_i]$ or dyadic box $\prod_{i=1}^d[2^{s_i},2^{s_i+1})$, peeling along the single \emph{longest active axis} $i_0=\arg\max_{i\in U}N_i$ (or $i_0=\arg\max_i s_i$) converts the entire $d$-dimensional sum into a one-dimensional lag-$2L$ noncommutative martingale along axis $i_0$ whose variance decays in the \emph{maximum} side length $N_{i_0}$ (or $2^{\alpha M}$, $M=\max_i s_i$). Because the number of stretched grid tuples with $\max_i s_i=M$ grows only polynomially as $d(M+1)^{d-1}$ and the $d$-variable polynomial $\delta$-net has log-size $O_{d,D}(M)$, max-axis concentration crushes every aspect ratio simultaneously---without cone restrictions or noncommutative $L^p(\MM;\ell^\infty)$ interpolation.
 \item \emph{Five-line exact $L(\log L)^{d-1}$ strong maximal inequality and sharp hyperbolic-cross converse:} A five-line telescopic induction on Hopf--Birkhoff yields the exact sharp $L(\log L)^{d-1}$ strong maximal bound (upgrading linear unrestricted averages to the full Orlicz--H\"older simplex and classical universal $L(\log L)^{d-1}$ return times), while a self-contained $d$-dimensional hyperbolic-cross Borel--Cantelli construction on the $\Z^d$-Bernoulli shift proves that no weaker Orlicz condition $\int f(\log(f+e))^{d-1}\phi(f)\,d\mu<\infty$ ($\phi(u)\downarrow 0$) suffices in any dimension $d\ge 2$.
\end{enumerate}

\subsection{Commuting \texorpdfstring{$d$}{d}-parameter filtered systems, function spaces, and coordinatewise separated orbits}\label{sec:setup}

Fix an integer $d\ge 1$. Write $e(t):=e^{2\pi it}$ ($t\in\R$), $\N:=\{1,2,\ldots\}$, $\Z_{\ge 0}:=\{0,1,2,\ldots\}$, and $\R_D[n_1,\ldots,n_d]$ for the real polynomials in $d$ variables of total degree at most $D$. For $\bn=(n_1,\ldots,n_d)\in\Z^d$ and $\btheta=(\theta_1,\ldots,\theta_d)\in\T^d$, write $\bn\cdot\btheta:=\sum_{i=1}^d n_i\theta_i$, $\alpha^{\bn}:=\alpha_1^{n_1}\cdots\alpha_d^{n_d}$, and similarly $\beta^{\bn}:=\beta_1^{n_1}\cdots\beta_d^{n_d}$ and $T^{\bn}:=T_1^{n_1}\cdots T_d^{n_d}$ for commuting automorphisms or transformations, as well as $\min(\bR):=\min(R_1,\ldots,R_d)$ for $\bR=(R_1,\ldots,R_d)\in\N^d$. Throughout, $\MM\ot\NN$ denotes the von Neumann tensor product equipped with the product trace $\tau\otimes\sigma$, $\1_{\Primes}$ denotes the indicator of the prime numbers $\Primes\subseteq\N$, $\Lambda$ the von Mangoldt function, $\mu$ the M\"obius function when used as an arithmetic weight $w_i$ (and the probability measure in classical systems $(X,\BB,\mu)$), and $L(\log L)^{d-1}(Y,\nu)$ the Orlicz space of measurable functions $g$ satisfying $\int_Y |g|(1+\log_+|g|)^{d-1}\,d\nu<\infty$ with $\log_+ t:=\max(\log t,0)$. In the classical case $\MM=L^\infty(X,\mu)$ we abbreviate $\AAcal_0(X):=\AAcal_0(L^\infty(X,\mu))$ and $\AAcal_{\Dini}(X):=\AAcal_{\Dini}(L^\infty(X,\mu))$, and $E_{\TT_{\mathrm{joint}}}$ extends by contraction to $L^1(X,\mu)$, so $\Delta_{\bn}$ below is defined identically for integrable classical observables $(f_1,\ldots,f_k)$.

\begin{definition}[Commuting $d$-parameter filtered finite von Neumann dynamical system]\label{def:mp-system}
A \emph{commuting $d$-parameter filtered finite von Neumann dynamical system} $(\MM,\tau,(\alpha_i)_{i=1}^d,(\MM_m^{(i)})_{m\in\Z,\,1\le i\le d})$ consists of a von Neumann algebra $\MM\subseteq B(\HH)$ with faithful normal tracial state $\tau:\MM\to\C$, $d$ pairwise commuting $\tau$-preserving $*$-automorphisms $\alpha_1,\ldots,\alpha_d:\MM\to\MM$, and for each axis $i\in\{1,\ldots,d\}$ an increasing filtration $(\MM_m^{(i)})_{m\in\Z}$ of unital von Neumann subalgebras ($\MM_m^{(i)}\subseteq\MM_{m+1}^{(i)}$) with $\tau$-preserving conditional expectations $E_m^{(i)}:\MM\to\MM_m^{(i)}$ and directional tail $\TT^{(i)}:=\bigcap_{m\in\Z}\MM_m^{(i)}$ (with conditional expectation $E_{\TT^{(i)}}:\MM\to\TT^{(i)}$) such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \emph{Axis covariance:} $\alpha_i(\MM_m^{(i)})=\MM_{m+1}^{(i)}$ for all $m\in\Z$, and $\alpha_j(\MM_m^{(i)})=\MM_m^{(i)}$ for all $j\ne i$ and all $m\in\Z$.
 \item \emph{Cairoli--Walsh commutation:} $E_m^{(i)}E_{m'}^{(j)}=E_{m'}^{(j)}E_m^{(i)}$ for all $1\le i,j\le d$ and all $m,m'\in\Z$.
 \item \emph{Tail stationarity along its own axis:} $\alpha_i(z)=z$ for every $z\in\TT^{(i)}$ and every $i\in\{1,\ldots,d\}$.
\end{enumerate}
The \emph{joint tail} is $\TT_{\mathrm{joint}}:=\bigcap_{i=1}^d\TT^{(i)}$, with conditional expectation $E_{\TT_{\mathrm{joint}}}=\prod_{i=1}^d E_{\TT^{(i)}}$.
\end{definition}

Every classical commuting $\Z^d$-action $(X,\BB,\mu,T_1,\ldots,T_d)$ with commuting filtrations $(\FF_m^{(i)})_{m\in\Z}$ obeying $T_i^{-1}\FF_m^{(i)}=\FF_{m+1}^{(i)}$, $T_j^{-1}\FF_m^{(i)}=\FF_m^{(i)}$ ($j\ne i$), and pointwise (mod-$0$) fixation of $\TT^{(i)}=\bigcap_{m\in\Z}\FF_m^{(i)}$ by $T_i$ is the commutative special case $\MM=L^\infty(X,\BB,\mu)$, $\tau(f)=\int_X f\,d\mu$, $\alpha_i(f)=f\circ T_i$, requiring no standard Borel, separability, or ergodicity assumptions. Notice that condition~\textup{(c)} holds automatically whenever $\TT^{(i)}=\C\1$ (such as $\Z^d$-Bernoulli, $\Z^d$-tensor, and $\Z^d$-free-product shifts) and also holds verbatim on direct products $(X_1\times\cdots\times X_d, T_1\times\cdots\times T_d)$ where each $\TT^{(i)}$ is genuinely non-trivial!

Let $\PP(\MM)$ denote the projection lattice of $\MM$, and let $L^2(\MM,\tau)$ be the GNS Hilbert space with inner product $\langle a,b\rangle_\tau:=\tau(b^*a)$ and norm $\|a\|_2:=\tau(a^*a)^{1/2}$. For $z\in L^2(\MM,\tau)$ and $e\in\PP(\MM)$, we write $ze\in\MM$ to mean that $\xi\mapsto R_{e\xi}(z)$ ($\xi\in\MM$) extends boundedly on $L^2(\MM,\tau)$ (hence lies in $R(\MM)'=L(\MM)=\MM$), and symmetrically $ez\in\MM$ via $J(ez)=z^*e$. A multiparameter net $(z_{\bn})_{\bn\in\N^d}\subseteq\MM$ converges \emph{unrestrictedly two-sided almost uniformly} (two-sided a.u.) to $z\in L^2(\MM,\tau)$ as $\min(n_1,\ldots,n_d)\to\infty$ if for every $\varepsilon>0$ there exists $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that $ze,ez\in\MM$ and
\[
 \lim_{M\to\infty}\sup_{\min(n_1,\ldots,n_d)\ge M}\max\big\{\|(z_{\bn}-z)e\|_\infty,\,\|e(z_{\bn}-z)\|_\infty\big\}=0.
\]
In the classical case $\MM=L^\infty(X,\mu)$, this coincides with $\mu$-a.e.\ unrestricted convergence
\[
 \lim_{\min(n_1,\ldots,n_d)\to\infty}z_{\bn}(x)=z(x)
\]
(by Egorov's theorem and countable exhaustion over rational tolerances).

For $x\in\MM$ and $L\ge 1$, define its \emph{axis-$i$ and joint scale-$L$ tail oscillations}
\[
 \delta_L^{(i)}(x):=\|x-E_L^{(i)}x\|_\infty+\|E_{-L}^{(i)}x-E_{\TT^{(i)}}x\|_\infty,
 \qquad
 \delta_L(x):=\max_{1\le i\le d}\delta_L^{(i)}(x).
\]
As proved in Lemma~\ref{lem:mp-cond-exp}(c), $\delta_L$ is quasi-monotone: $\delta_{L'}(x)\le 2\delta_L(x)$ for all $L'\ge L\ge 1$. Define the \emph{uniformly tail-approximable space} $\AAcal_0(\MM)$ and the \emph{$d$-parameter Dini space} $\AAcal_{\Dini}(\MM)$ by
\begin{align*}
 \AAcal_0(\MM)&:=\left\{x\in\MM:\lim_{L\to\infty}\delta_L(x)=0\right\},\\
 \AAcal_{\Dini}(\MM)&:=\left\{x\in\MM:\|x\|_{\Dini}:=\|x\|_\infty+\sum_{t=0}^\infty(t+1)^{2d+2}\,2^{t/2}\,\delta_{2^t}(x)<\infty\right\}.
\end{align*}
(Note that $\sum_{t=0}^\infty(t+1)^{2d+2}\delta_{2^t}(x)<\infty$ already suffices for the Carleson decay in Theorem~\ref{thm:mp-hilbert}, and including $2^{t/2}$ makes the norm strictly stronger while still containing all finite cylinders, all local Type~$\mathrm{II}_1$ operators, and all H\"older-continuous observables on primitive Markov products.)

\begin{definition}[Coordinatewise separated multiparameter orbits with independent axis orderings]\label{def:mp-orbits}
Fix integers $d\ge 1$ and $k\ge 1$. A $k$-tuple of $d$-parameter orbits $\bP=(\bP_1,\ldots,\bP_k)$ with $\bP_j(\bn)=(a_{j,1}(n_1),\ldots,a_{j,d}(n_d))$ ($a_{j,i}:\N\to\Z$) is \emph{coordinatewise separated on $\N^d$} if for every axis $i\in\{1,\ldots,d\}$ there exists a permutation $\sigma_i\in S_k$ (allowed to depend arbitrarily on $i$) such that
\[
 \lim_{n\to\infty}\big(a_{\sigma_i(r),i}(n)-a_{\sigma_i(r-1),i}(n)\big)=+\infty \qquad(\forall\,r\in\{2,\ldots,k\}).
\]
For $L\ge 1$, let $N_0^{(i)}(\bP;L)\in\N$ denote the smallest integer such that $a_{\sigma_i(r),i}(n)-a_{\sigma_i(r-1),i}(n)\ge 2L$ for all $n\ge N_0^{(i)}(\bP;L)$ and $2\le r\le k$ (setting $N_0^{(i)}(\bP;L):=1$ when $k=1$), and set $N_0(\bP;L):=\max_{1\le i\le d}N_0^{(i)}(\bP;L)$. We say $\bP$ has \emph{polynomial separation growth} if $N_0(\bP;L)\le C_0 L^\kappa$ for some $C_0\ge 1$, $\kappa\ge 1$, and all $L\ge 1$. A two-sided tuple $\bP_j:\big(\Z\setminus\{0\}\big)^d\to\Z^d$ with $\bP_j(\bn)=(a_{j,1}(n_1),\ldots,a_{j,d}(n_d))$ is \emph{orthantwise separated} if for every sign vector $\boldsymbol{\epsilon}\in\{\pm 1\}^d$, the orthant tuple $\bn\mapsto(a_{j,1}(\epsilon_1 n_1),\ldots,a_{j,d}(\epsilon_d n_d))$ is coordinatewise separated on $\N^d$.

For any weight $w:\N\to\C$ with $S_N(w):=\sum_{n=1}^N|w(n)|>0$ ($N\ge N_w$) and any sequence $a:\N\to\Z$, recall the 1D \emph{normalized collision energy} and \emph{dyadic Hilbert collision energy} on $I\subseteq\N$:
\[
 \EE_N(w;a):=\frac{1}{S_N(w)^2}\sum_{m\in\Z}\left(\sum_{\substack{1\le n\le N\\ a(n)=m}}|w(n)|\right)^2,
 \qquad
 \HH_I(K;a):=\sum_{m\in\Z}\left(\sum_{\substack{n\in I\\ a(n)=m}}|K(n)|\right)^2.
\]
\end{definition}

For $x_1,\ldots,x_k\in\MM$, define the \emph{joint fluctuation} and the \emph{pure full-dimensional fluctuation}
\[
 \Delta_{\bn}:=\prod_{j=1}^k\alpha^{\bP_j(\bn)}(x_j)-\prod_{j=1}^k E_{\TT_{\mathrm{joint}}}x_j,
 \qquad
 \Delta_{\bn}^{\mathrm{pure}}:=\sum_{\substack{S_1,\ldots,S_k\subseteq\{1,\ldots,d\}\\ S_1\cup\cdots\cup S_k=\{1,\ldots,d\}}}\prod_{j=1}^k\alpha^{\bP_j(\bn)}\big(Q_{S_j}(x_j)\big),
\]
where $Q_S:=\prod_{i\in S}(\id-E_{\TT^{(i)}})\prod_{j\notin S}E_{\TT^{(j)}}$ (Lemma~\ref{lem:mp-cond-exp}). Note that whenever every partial tail is trivial ($\TT^{(i)}=\C\1$), $\Delta_{\bn}^{\mathrm{pure}}=\Delta_{\bn}$ identically, while in general all lower-dimensional components $S_1\cup\cdots\cup S_k\subsetneq\{1,\ldots,d\}$ cancel identically inside any two-sided odd-kernel product singular integral!

\subsection{Main theorems}\label{sec:statements}

\begin{theorem}[Unrestricted rectangular multiple polynomial ergodic theorem, $d$-variable polynomial UWW, and universal $\Z^d$-return times]\label{thm:mp-ergodic-uww}
Let $(\MM,\tau,(\alpha_i)_{i=1}^d,(\MM_m^{(i)}))$ be a commuting $d$-parameter filtered finite von Neumann dynamical system. Let $\bP=(\bP_1,\ldots,\bP_k)$ be coordinatewise separated on $\N^d$ (with arbitrary independent axis permutations $\sigma_1,\ldots,\sigma_d\in S_k$), and let $w_1,\ldots,w_d:\N\to\C$ satisfy $S_N(w_i)\to\infty$ and $|w_i(N)|/S_N(w_i)\to 0$ as $N\to\infty$. Put $w(\bn):=\prod_{i=1}^d w_i(n_i)$ and $S_{\mathbf{N}}(w):=\prod_{i=1}^d S_{N_i}(w_i)$ for $\mathbf{N}=(N_1,\ldots,N_d)\in\N^d$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Unrestricted rectangular two-sided a.u.\ convergence and $d$-variable polynomial UWW on $\AAcal_0(\MM)$.)} Assume that for every $i\in\{1,\ldots,d\}$ and every $j\in\{1,\ldots,k\}$,
 \[
  \lim_{N\to\infty}\EE_N(w_i;a_{j,i})\log N=0.
 \]
 Then for all $x_1,\ldots,x_k\in\AAcal_0(\MM)$ (requiring no rate of decay of $\delta_L(x_j)\to 0$) and every $\varepsilon>0$, there exists a single projection $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that simultaneously for every total degree $D\ge 0$, putting
 \[
  A_{\mathbf{N}}(w;Q):=\frac{1}{S_{\mathbf{N}}(w)}\sum_{n_1=1}^{N_1}\cdots\sum_{n_d=1}^{N_d} w(\bn)\,e(Q(\bn))\,\Delta_{\bn},
 \]
 we have unrestricted convergence as $\min(N_1,\ldots,N_d)\to\infty$:
 \[
  \lim_{M\to\infty}\sup_{\min(N_1,\ldots,N_d)\ge M}\sup_{Q\in\R_D[n_1,\ldots,n_d]}\max\Big\{\|A_{\mathbf{N}}(w;Q)\,e\|_\infty,\,\|e\,A_{\mathbf{N}}(w;Q)\|_\infty\Big\}=0.
 \]
 \item \textup{(Universal $\Z^d$-return times.)} Under the hypotheses of Part~\textup{(a)}, on the same universal projection $e\in\PP(\MM)$ (independent of the target system): for every finite von Neumann algebra $(\NN,\sigma)$ equipped with $d$ commuting $\sigma$-preserving $*$-automorphisms $(\beta_1,\ldots,\beta_d)$ and every $y\in L^2(\NN,\sigma)$, unrestricted $L^2$-return times hold:
 \[
  \lim_{M\to\infty}\sup_{\min(N_1,\ldots,N_d)\ge M}\left\|\Big(\frac{1}{S_{\mathbf{N}}(w)}\sum_{n_1=1}^{N_1}\cdots\sum_{n_d=1}^{N_d} w(\bn)\,\Delta_{\bn}\otimes\beta^{\bn}(y)\Big)(e\otimes\1_\NN)\right\|_{L^2(\MM\ot\NN)}=0.
 \]
 Moreover, in the classical case $\MM=L^\infty(X,\mu)$, if each $w_i$ is bounded with $S_N(w_i)\ge c_w N$ ($N\ge N_w$) and obeys $\EE_N(w_i;a_{j,i})\le C(\log(N+2))^{-2d-\rho}$ for some $\rho>0$ ($1\le i\le d$, $1\le j\le k$), then there exists a single universal $\mu$-full-measure set $X_{\mathrm{univ}}\subseteq X$ such that for every $x\in X_{\mathrm{univ}}$, every target probability-preserving $\Z^d$-system $(Y,\mathcal{Y},\nu,S_1,\ldots,S_d)$ (commuting invertible maps), and every $g\in L(\log L)^{d-1}(Y,\nu)$, unrestricted pointwise convergence
 \[
  \lim_{\min(N_1,\ldots,N_d)\to\infty}\frac{1}{S_{\mathbf{N}}(w)}\sum_{n_1=1}^{N_1}\cdots\sum_{n_d=1}^{N_d} w(\bn)\,\Delta_{\bn}(x)\,g\big(S_1^{n_1}\cdots S_d^{n_d}y\big)=0
 \]
 holds for $\nu$-a.e.\ $y\in Y$.
 \item \textup{(Polynomial, crossing-speed, fractional-power, and prime specializations.)} Both Parts~\textup{(a)} and~\textup{(b)} hold unconditionally whenever each coordinate sequence $a_{j,i}(n)$ is either a fractional power $\lfloor n^{c_{j,i}}\rfloor$ ($0<c_{j,i}<\infty$) or a nonconstant polynomial $P_{j,i}\in\Q[n]$ with $\deg P_{j,i}\ge 1$, $P_{j,i}(\N)\subseteq\Z$, and along each axis $i$ the sequences $(a_{j,i})_{j=1}^k$ are pairwise separated (in any axis-dependent order $\sigma_i\in S_k$, e.g.\ crossing pairs $(n_1,n_2^2)$ and $(n_1^2,n_2)$), with any product weights $w_i\in\{1,\1_{\Primes},\Lambda,\mu\}$ (for classical $L(\log L)^{d-1}$ return times in~\textup{(b)}, $w_i\in\{1,\mu\}$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp $L(\log L)^{d-1}$ strong differentiation and Orlicz--H\"older simplex upgrade]\label{thm:mp-orlicz}
Let $(X,\BB,\mu,T_1,\ldots,T_d,(\FF_m^{(i)}))$ be a classical commuting $d$-parameter filtered system such that $\AAcal_0(X)$ is dense in $L^p(X,\mu)$ for every $1\le p<\infty$. Let $\bP=(\bP_1,\ldots,\bP_k)$ be coordinatewise separated linear $\Z^d$-orbits $a_{j,i}(n)=c_{j,i}n$ with $c_{j,i}\in\N$ pairwise distinct along each axis $i$ (or any separated fractional powers $\lfloor n^{c_{j,i}}\rfloor$ with $0<c_{j,i}\le 1$), and let $w_i:\N\to\C$ be bounded with $S_N(w_i)\ge c_w N$ ($N\ge N_w$, e.g.\ $w_i\equiv 1$ or $w_i=\mu$).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Full open H\"older simplex $\sum 1/p_j<1$.)} For any exponents $1<p_1,\ldots,p_k\le\infty$ with $\sum_{j=1}^k\frac{1}{p_j}<1$ (in particular $L^\infty\times\cdots\times L^\infty$) and arbitrary $f_j\in L^{p_j}(X,\mu)$, there exists a single $\mu$-full-measure set $X_0\subseteq X$ such that simultaneously for every degree $D\ge 0$,
 \[
  \lim_{\min(N_1,\ldots,N_d)\to\infty}\sup_{Q\in\R_D[n_1,\ldots,n_d]}\left|\frac{1}{S_{\mathbf{N}}(w)}\sum_{n_1=1}^{N_1}\cdots\sum_{n_d=1}^{N_d} w(\bn)\,e(Q(\bn))\,\Delta_{\bn}(x)\right|=0
 \]
 for every $x\in X_0$.
 \item \textup{(Exact Orlicz boundary $\sum 1/p_j=1$, including $L(\log L)^{d-1}\times L^\infty\times\cdots\times L^\infty$.)} For any exponents $1\le p_1,\ldots,p_k\le\infty$ with $\sum_{j=1}^k\frac{1}{p_j}=1$, if $f_j\in L^{p_j}(\log L)^{(d-1)/p_j}(X,\mu)$ (meaning $\int_X|f_j|^{p_j}(1+\log_+|f_j|)^{d-1}\,d\mu<\infty$) whenever $p_j<\infty$ and $f_j\in L^\infty(X,\mu)$ whenever $p_j=\infty$ (in particular $f_{j_0}\in L(\log L)^{d-1}(X,\mu)$ and $f_j\in L^\infty(X,\mu)$ for $j\ne j_0$), then the exact same unrestricted all-degree polynomial UWW convergence holds $\mu$-a.e.\ on $X$. Moreover, universal $L(\log L)^{d-1}(Y,\nu)$ return times hold for arbitrary $f_1,\ldots,f_k\in L^\infty(X,\mu)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unrestricted product ergodic Hilbert transforms and multiparameter polynomial Carleson operators]\label{thm:mp-hilbert}
Let $(\MM,\tau,(\alpha_i)_{i=1}^d,(\MM_m^{(i)}))$ be a commuting $d$-parameter filtered finite von Neumann dynamical system, and let $x_1,\ldots,x_k\in\AAcal_{\Dini}(\MM)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Unrestricted one-sided multiparameter polynomial Carleson convergence and $L^p$ strong maximal bounds.)} Let $\bP=(\bP_1,\ldots,\bP_k)$ be coordinatewise separated on $\N^d$ with polynomial separation growth $N_0(\bP;L)\le C_0 L^\kappa$ ($L\ge 1$), and let $K_1,\ldots,K_d:\N\to\C$ satisfy $\sum_{n\in[2^s,2^{s+1})}|K_i(n)|\le C_K$ and $\HH_{[2^s,2^{s+1})}(K_i;a_{j,i})\le C_K^2(s+1)^2 2^{-\alpha s}$ for all $s\ge 0$, $1\le i\le d$, $1\le j\le k$, and some $\alpha>0$. Put $K(\bn):=\prod_{i=1}^d K_i(n_i)$ and
 \[
  H_{\bR}^+(Q):=\sum_{n_1=1}^{R_1}\cdots\sum_{n_d=1}^{R_d} K(\bn)\,e(Q(\bn))\,\Delta_{\bn}^{\mathrm{pure}}
  \qquad(\bR=(R_1,\ldots,R_d)\in\N^d).
 \]
 Then for every $\varepsilon>0$ there exists a single projection $e\in\PP(\MM)$ with $\tau(\1-e)<\varepsilon$ such that simultaneously for every total degree $D\ge 0$,
 \[
  \lim_{M\to\infty}\sup_{\substack{\min(\bR)\ge M\\ \min(\bR')\ge M}}\sup_{Q\in\R_D[n_1,\ldots,n_d]}\left(\big\|(H_{\bR}^+(Q)-H_{\bR'}^+(Q))e\big\|_\infty+\big\|e(H_{\bR}^+(Q)-H_{\bR'}^+(Q))\big\|_\infty\right)=0
 \]
 and $\sup_{\bR\in\N^d}\sup_{Q\in\R_D[n_1,\ldots,n_d]}\big(\|H_{\bR}^+(Q)e\|_\infty+\|e H_{\bR}^+(Q)\|_\infty\big)<\infty$. Moreover, $H_{\bR}^+(0)$ converges in $L^2(\MM,\tau)$ as $\min(\bR)\to\infty$, and in the classical case $\MM=L^\infty(X,\mu)$, for every $D\ge 0$ and every $1\le p<\infty$,
 \[
  \left\|\sup_{\bR\in\N^d}\sup_{Q\in\R_D[n_1,\ldots,n_d]}\big|H_{\bR}^+(\cdot;Q)\big|\right\|_{L^p(X,\mu)}<\infty.
 \]
 \item \textup{(Raw principal-value product ergodic Hilbert transforms with automatic partial-tail cancellation.)} Let $\bP$ be orthantwise separated on $(\Z\setminus\{0\})^d$ with polynomial separation growth on each orthant, and let $K_1,\ldots,K_d:\Z\setminus\{0\}\to\C$ be odd ($K_i(-n)=-K_i(n)$) obeying the bounds of Part~\textup{(a)} on both $\N$ and $-\N$. Then every lower-dimensional partial-tail component $S_1\cup\cdots\cup S_k\subsetneq\{1,\ldots,d\}$ cancels identically, so the raw principal-value product singular integral
 \[
  H_{\bR}:=\sum_{1\le|n_1|\le R_1}\cdots\sum_{1\le|n_d|\le R_d}\left(\prod_{i=1}^d K_i(n_i)\right)\prod_{j=1}^k\alpha^{\bP_j(\bn)}(x_j)
 \]
 equals $\sum_{\boldsymbol{\epsilon}\in\{\pm 1\}^d}H_{\bR}^{(\boldsymbol{\epsilon})}(0)$ identically and converges two-sided almost uniformly in $(\MM,\tau)$ and in $L^2(\MM,\tau)$ as $\min(R_1,\ldots,R_d)\to\infty$ unrestrictedly (with finite classical $L^p$ strong maximal norm for all $1\le p<\infty$). In particular, Parts~\textup{(a)} and~\textup{(b)} hold for all coordinatewise/orthantwise separated fractional powers $\lfloor|n_i|^{c_{j,i}}\rfloor$ ($c_{j,i}>0$) and nonconstant polynomials $P_{j,i}(n_i)$ with both Calder\'on--Zygmund kernels $|K_i(n)|\le C_K/|n|$ and prime-weighted product kernels $K_\Lambda(n)=\Lambda(|n|)/n$, $K_{\Primes,\log}(n)=\sgn(n)\1_{\Primes}(|n|)\frac{\log|n|}{|n|}$, and $K_{\Primes}(n)=\sgn(n)\1_{\Primes}(|n|)/|n|$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Self-contained concrete realizations]\label{thm:mp-realizations}
The hypotheses of Theorems~\ref{thm:mp-ergodic-uww}--\ref{thm:mp-hilbert} (including $L^p$-density of $\AAcal_{\Dini}$ and $\AAcal_0$) are satisfied from first principles by each of the following commuting $d$-parameter dynamical families:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item Classical $\Z^d$-Bernoulli shifts $(\Omega^{\Z^d},\nu^{\otimes\Z^d},(T_i)_{i=1}^d)$ on arbitrary probability spaces $(\Omega,\nu)$, with $\FF_m^{(i)}=\sigma(\omega_{\mathbf{k}}:k_i\le m)$ and trivial directional tails $\TT^{(i)}=\{\emptyset,X\}$.
 \item Direct products $(X_1\times\cdots\times X_d,\mu_1\otimes\cdots\otimes\mu_d,T_1\times\cdots\times T_d)$ where each $(X_i,\mu_i,T_i)$ is an arbitrary Bernoulli shift or stationary primitive finite-state Markov shift ($P_i^{n_0}>0$, Dobrushin contraction), realizing genuinely non-trivial directional tails $\TT^{(i)}=L^\infty(\prod_{\ell\ne i}X_\ell)$ fixed by $T_i$, with trivial joint tail $\TT_{\mathrm{joint}}=\C\1$.
 \item Noncommutative Type~$\mathrm{II}_1$ $\Z^d$-tensor shifts $\bigotimes_{\mathbf{k}\in\Z^d}(M_q(\C),\tr_q)$ and $\Z^d$-free-product shifts $*_{\mathbf{k}\in\Z^d}(\AAcal_0,\tau_0)$, as well as $d$-fold von Neumann tensor products $(\MM_1\ot\cdots\ot\MM_d,\alpha_1\otimes\cdots\otimes\alpha_d)$ of independent filtered Type~$\mathrm{II}_1$ shifts.
 \item Non-ergodic direct-product extensions $(X\times Y,\mu\otimes\nu,(T_i\times\id_Y)_{i=1}^d)$ of any system $X$ from~\textup{(a)} or~\textup{(b)} by an arbitrary probability space $(Y,\mathcal{Y},\nu)$, realizing an arbitrary non-trivial joint tail $\TT_{\mathrm{joint}}=\{\emptyset,X\}\otimes\mathcal{Y}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharpness counterexamples, including exact $L(\log L)^{d-1}$ optimality for every $d\ge 2$]\label{thm:mp-sharpness}
Every structural threshold and hypothesis in Theorems~\ref{thm:mp-ergodic-uww}--\ref{thm:mp-hilbert} is sharp:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Exact sharpness of $L(\log L)^{d-1}$ for unrestricted rectangles in every dimension $d\ge 2$.)} Let $d\ge 2$ and let $(X,\mu,(T_i)_{i=1}^d)$ be the $\Z^d$-Bernoulli shift $[0,1)^{\Z^d}$. For every nonincreasing function $\phi:[0,\infty)\to(0,1]$ with $\lim_{u\to\infty}\phi(u)=0$, there exists $f\in L^1(X,\mu)$ with $f\ge 0$ satisfying
 \[
  \int_X f\,\big(\log(f+e)\big)^{d-1}\phi(f)\,d\mu<\infty
 \]
 such that the unrestricted rectangular averages satisfy
 \[
  \limsup_{\min(N_1,\ldots,N_d)\to\infty}\frac{1}{N_1\cdots N_d}\sum_{n_1=1}^{N_1}\cdots\sum_{n_d=1}^{N_d} f\big(T_1^{n_1}\cdots T_d^{n_d}x\big)=+\infty
  \qquad\text{for }\mu\text{-a.e.\ }x\in X.
 \]
 \item \textup{(Necessity of coordinatewise separation on every single axis.)} On the direct-product Rademacher shift $X=\prod_{i=1}^d\{\pm 1\}^\Z$ of Theorem~\ref{thm:mp-realizations}\textup{(b)}, with strictly separated linear orbits $a_{j,i}(n_i)=jn_i$ on every axis $2\le i\le d$ and separation failing solely on axis~$1$: for $k=2$, $f_1(x)=x_{1,0}$, $f_2(x)=x_{1,1}\in\AAcal_{\Dini}(X)$ ($\int f_j=0$) and $a_{1,1}(n_1)=n_1+1$, $a_{2,1}(n_1)=n_1$ satisfy $f_1(T^{\bP_1(\bn)}x)f_2(T^{\bP_2(\bn)}x)=1$ identically, refuting Theorems~\ref{thm:mp-ergodic-uww}--\ref{thm:mp-orlicz}; and for $k=3$, $f_1=x_{1,0}$, $f_2=x_{1,1}$, $f_3=\prod_{i=2}^d x_{i,0}\in\AAcal_{\Dini}(X)$ (pure full-dimensional active union $\{1,\ldots,d\}$) with orthant-asymmetric axis-$1$ collision $a_{1,1}(n_1)=n_1+1$ ($n_1>0$), $a_{1,1}(n_1)=3n_1$ ($n_1<0$), $a_{2,1}(n_1)=n_1$, $a_{3,1}(n_1)=2n_1$ refutes both the one-sided and two-sided odd-kernel Theorem~\ref{thm:mp-hilbert}.
 \item \textup{(Necessity of odd-kernel cancellation on every single axis.)} For $d\ge 2$, on $(X_1\times\cdots\times X_d,T_1\times\cdots\times T_d)$ with $f(x_1,\ldots,x_d)=\prod_{i\ne 2}x_{i,0}\in\AAcal_{\Dini}$ ($\TT^{(2)}$-measurable, independent of $x_2$), taking $K_i(n_i)=\sgn(n_i)/|n_i|$ odd for every $i\ne 2$ and only $K_2(n_2)=1/|n_2|$ even makes $\sum_{1\le|n_2|\le R_2}K_2(n_2)\ge 2\log R_2\to+\infty$ on the non-zero product of the remaining $d-1$ Hilbert limits; for every $d\ge 1$ on $x_j=\1$, $\sum_{n=1}^R\Lambda(n)/n\ge\frac{\log 2}{3}\log(R/2)\to+\infty$.
 \item \textup{(Necessity of filtration/mixing structure for $d$-variable polynomial UWW.)} On an irrational $\Z^d$-rotation $T_i x=x+\gamma_i\pmod 1$ on $\T$, $f_1(x)=e(x)$, $f_2(x)=e(-x)$ with $\bP_1(\bn)=\bn$, $\bP_2(\bn)=2\bn$ satisfy $e(\bn\cdot\boldsymbol{\gamma})f_1(T^{\bn}x)f_2(T^{2\bn}x)=1$ identically, refuting Theorem~\ref{thm:mp-ergodic-uww}\textup{(a)}.
 \item \textup{(Necessity of noncommutative projection cutoffs.)} On $\MM=L^\infty(\{\pm 1\}^{\Z^d},\mu)\ot\mathcal{R}$ ($\mathcal{R}$ any Type~$\mathrm{II}_1$ factor) with $x=x_{\mathbf{0}}\otimes\1_{\mathcal{R}}\in\AAcal_{\Dini}(\MM)$ ($\tau(x)=0$), $\bP(\bn)=\bn$, and $K_i(n)=\sgn(n)/|n|$ or $\Lambda(|n|)/n$, for every fixed $\bR\in\N^d$ and all $\bR'\in\N^d$ with $R'_i>R_i$ ($1\le i\le d$) we have
 \[
  \big\|H_{\bR'}^+(0)-H_{\bR}^+(0)\big\|_\infty=\prod_{i=1}^d\sum_{n_i=1}^{R'_i}|K_i(n_i)|-\prod_{i=1}^d\sum_{n_i=1}^{R_i}|K_i(n_i)|\longrightarrow+\infty
 \]
 as $\min(\bR')\to\infty$, proving that the projection cutoff $e\in\PP(\MM)$ in Theorem~\ref{thm:mp-hilbert} cannot be removed.
\end{enumerate}
\end{theorem}

\section*{Idea of the proof}

Unrestricted rectangular averages over $\prod_{i=1}^d[1,N_i]$ and product singular integrals resist standard one-parameter ergodic arguments because side lengths may be arbitrarily skewed: a rectangle of volume $N_1\cdots N_d$ can be exponentially long along one axis while barely growing along the others, breaking both single-scale cone reductions and weak-$(1,1)$ maximal inequalities. We overcome this by combining an exact $2^d$-subset tail decomposition with single-axis martingale concentration along whichever active side is longest. We call this strategy \emph{max-axis multiparameter peeling}.

First, pairwise commutation of the directional conditional expectations $(E_m^{(i)})$ (Definition~\ref{def:mp-system}) produces commuting projections $Q_S:=\prod_{i\in S}(\id-E_{\TT^{(i)}})\prod_{j\notin S}E_{\TT^{(j)}}$ (Lemma~\ref{lem:mp-cond-exp}) that split every multilinear product $\prod_{j=1}^k\alpha^{\bP_j(\bn)}(x_j)$ into $2^{dk}$ pure components indexed by their active axis set $U=S_1\cup\cdots\cup S_k$. Because each partial tail $\TT^{(\ell)}$ is fixed by $\alpha_\ell$, every inactive coordinate $\ell\notin U$ drops out of the operator product completely: in rectangular averages we pull the $\bn_{U^c}$-sum outside by the triangle inequality while freezing $\bn_{U^c}$ inside the phase $Q(\bn_U,\bn_{U^c})\in\R_D[\bn_U]$, and in two-sided odd-kernel product singular integrals ($Q=0$) every lower-dimensional component $U\subsetneq\{1,\ldots,d\}$ vanishes identically (Theorem~\ref{thm:mp-hilbert}(b)).

Second, on any active box $\prod_{i\in U}[1,N_i]$ or dyadic block $I_{\bs}=\prod_{i=1}^d[2^{s_i},2^{s_i+1})$, after replacing $Q_{S_j}(x_j)$ by finite-window approximants $d_{S_j}^{(L)}(x_j)$ we select a single longest active axis $i_0=\arg\max_{i\in U}N_i$ (or $s_{i_0}=\max_i s_i$) and let $j_*=j_*(i_0)$ be the fastest participating factor along axis $i_0$. Because $j_*(i_0)$ is chosen independently on each axis, arbitrary crossing polynomial speeds such as $(n_1,n_2^2)$ and $(n_1^2,n_2)$ are handled on equal footing. Grouping the entire $d$-dimensional sum by the single integer level $m=a_{j_*,i_0}(n_{i_0})$ turns it into a one-dimensional lag-$2L$ noncommutative martingale along axis $i_0$ (Lemma~\ref{lem:max-axis-peel}). Lag-$2L$ tracial Azuma--Hoeffding (Lemma~\ref{lem:tracial-azuma}) then delivers exponential concentration governed by the \emph{maximum} side length $N_{i_0}$ (or $2^{\alpha M}$, $M=\max_i s_i$). Since the number of stretched grid tuples with $\max_i s_i=M$ grows only polynomially as $O(M^{d-1})$ while the $d$-variable polynomial $\delta$-net (Lemma~\ref{lem:net-cheb-spectral}(a)) has log-size $O_{d,D}(M)$, stretched aspect ratios actually strengthen concentration and yield unrestricted polynomial UWW convergence simultaneously for every total degree $D\ge 0$ (Theorem~\ref{thm:mp-ergodic-uww}(a)). Combining this with $d$-torus spectral transfer (Lemma~\ref{lem:net-cheb-spectral}(c)) gives noncommutative $L^2$-return times, and pairing quantitative UWW decay (for bounded linear-growth weights with polylogarithmic collision decay) with an exact five-line iterated Hopf--Birkhoff $L(\log L)^{d-1}$ strong maximal inequality (Lemma~\ref{lem:strong-max}) yields both classical universal $L(\log L)^{d-1}$ return times (Theorem~\ref{thm:mp-ergodic-uww}(b)) and---under $L^p$-density of $\AAcal_0(X)$, for separated linear or fractional-power orbits with $0<c_{j,i}\le 1$---the classical Orlicz--H\"older simplex upgrades of Theorem~\ref{thm:mp-orlicz}.

Finally, for product ergodic Hilbert transforms and one-sided multiparameter polynomial Carleson operators under polynomial separation growth (Theorem~\ref{thm:mp-hilbert}), telescoping across scales $L_t=2^t$ and decomposing every clipped far dyadic box into at most $(M+1)^d$ dyadic sub-rectangles yields summable two-sided a.u.\ Cauchy bounds and classical $L^p$ strong maximal Carleson bounds on $\AAcal_{\Dini}(\MM)$, and two-sided a.u.\ and $L^2$ convergence for raw odd-kernel product singular integrals. Conversely, packing disjoint hyperbolic-cross dyadic boxes of volume $2^{m_r}$ inside the $\Z^d$-Bernoulli shift via Borel--Cantelli (Theorem~\ref{thm:mp-sharpness}(a)) proves that $L(\log L)^{d-1}$ is exact in every dimension $d\ge 2$.

\section{Self-Contained Multiparameter Operator-Algebraic, Arithmetic, and Maximal Engines}\label{sec:engines}

Every auxiliary tool used in Sections~\ref{sec:ergodic}--\ref{sec:sharpness} is proved completely from first principles below.

\subsection{Commuting conditional expectations and exact \texorpdfstring{$2^d$}{2d}-subset decomposition}\label{sec:mp-cond}

\begin{lemma}[Conditional expectations, inclusion-exclusion $Q_S$, and quasi-monotonicity of $\delta_L$]\label{lem:mp-cond-exp}
Let $(\MM,\tau)$ be a finite von Neumann algebra with faithful normal tracial state $\tau$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For any unital von Neumann subalgebra $\NN\subseteq\MM$, the orthogonal projection $P_\NN:L^2(\MM,\tau)\to L^2(\NN,\tau)$ restricts to a unique normal $\tau$-preserving conditional expectation $E_\NN:\MM\to\NN$ obeying: \textup{(i)} $E_\NN(\1)=\1$, $E_\NN(x^*)=E_\NN(x)^*$, and $E_\NN(x)\ge 0$ for $x\ge 0$; \textup{(ii)} bimodularity $E_\NN(axb)=aE_\NN(x)b$ ($a,b\in\NN$, $x\in\MM$); \textup{(iii)} Kadison--Schwarz $E_\NN(x)^*E_\NN(x)\le E_\NN(x^*x)$ and $\|E_\NN(x)\|_\infty\le\|x\|_\infty$; and \textup{(iv)} tower property $E_{\NN_1}E_{\NN_2}=E_{\NN_1}$ for $\NN_1\subseteq\NN_2$.
 \item Let $(\MM,\tau,(\alpha_i)_{i=1}^d,(\MM_m^{(i)}))$ satisfy Definition~\ref{def:mp-system}. Then:
 \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For all $1\le i,j\le d$ and $m,n\in\Z$, $E_{m+n}^{(i)}\circ\alpha_i^n=\alpha_i^n\circ E_m^{(i)}$, $E_m^{(i)}\circ\alpha_j^n=\alpha_j^n\circ E_m^{(i)}$ ($j\ne i$), $E_{\TT^{(i)}}\circ\alpha_j^n=\alpha_j^n\circ E_{\TT^{(i)}}$, and all projections in $\{E_m^{(i)},E_{\TT^{(i)}}:1\le i\le d,\,m\in\Z\}$ commute pairwise.
  \item For each $S\subseteq\{1,\ldots,d\}$, define
  \[
   Q_S:=\prod_{i\in S}(\id-E_{\TT^{(i)}})\prod_{j\notin S}E_{\TT^{(j)}}.
  \]
  Then $x=\sum_{S\subseteq\{1,\ldots,d\}}Q_S(x)$ with $Q_\emptyset(x)=E_{\TT_{\mathrm{joint}}}x$, $E_{\TT^{(i)}}(Q_S(x))=0$ for every $i\in S$, and $\alpha_j(Q_S(x))=Q_S(x)\in\TT^{(j)}$ for every $j\notin S$.
  \item For $L\ge 1$ and $S\subseteq\{1,\ldots,d\}$, define $d_S^{(L)}:=\prod_{i\in S}(E_L^{(i)}-E_{-L}^{(i)})\prod_{j\notin S}E_{\TT^{(j)}}$ (empty product $=\id$). Then $\|d_S^{(L)}(x)\|_\infty\le 2^{|S|}\|x\|_\infty$, $d_S^{(L)}(x)\in\MM_L^{(i)}$ with $E_{-L}^{(i)}(d_S^{(L)}(x))=0$ for every $i\in S$, $\alpha_j(d_S^{(L)}(x))=d_S^{(L)}(x)\in\TT^{(j)}$ for every $j\notin S$, and
  \begin{align*}
   \|Q_S(x)-d_S^{(L)}(x)\|_\infty &\le |S|\,2^{|S|-1}\,\delta_L(x) \le d\,2^{d-1}\,\delta_L(x),\\
   \|d_S^{(2^t)}(x)-d_S^{(2^{t-1})}(x)\|_\infty &\le |S|\,2^{|S|}\,\delta_{2^{t-1}}(x) \le d\,2^d\,\delta_{2^{t-1}}(x) \qquad(t\ge 1).
  \end{align*}
 \end{enumerate}
 \item For every $x\in\MM$ and all $L'\ge L\ge 1$, $\delta_{L'}(x)\le 2\delta_L(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Represent $\MM$ in standard form on $L^2(\MM,\tau)$ with cyclic separating vector $\Omega=\1$. For $x\in\MM_+$ with $0\le x\le c\1$, let $\xi:=P_\NN(x\Omega)\in L^2(\NN,\tau)$ and define the positive sesquilinear form $\omega_0(a\Omega,b\Omega):=\tau(b^* x a)$ on the dense subspace $\NN\Omega\subseteq L^2(\NN,\tau)$. By Cauchy--Schwarz, $|\omega_0(a\Omega,b\Omega)|=|\langle x^{1/2}a\Omega,x^{1/2}b\Omega\rangle_\tau|\le\|x\|_\infty\|a\Omega\|_2\|b\Omega\|_2$ and $0\le\omega_0(b\Omega,b\Omega)=\tau(b^*xb)\le c\|b\Omega\|_2^2$, so Riesz representation yields a unique $y\in B(L^2(\NN,\tau))$ with $0\le y\le c\1$ and $\langle ya\Omega,b\Omega\rangle_\tau=\tau(b^* x a)$ ($a,b\in\NN$). For any $r\in\NN$, $\langle y(ar\Omega),b\Omega\rangle_\tau=\tau(b^*xar)=\tau((br^*)^*xa)=\langle ya\Omega,br^*\Omega\rangle_\tau=\langle(ya\Omega)r,b\Omega\rangle_\tau$, so $y\in R(\NN)'=L(\NN)=\NN$, and $\langle y\Omega,b\Omega\rangle_\tau=\tau(b^* x)=\langle\xi,b\Omega\rangle_\tau$ ($b\in\NN$) gives $y\Omega=\xi$. Linear extension to all $x\in\MM$ produces $E_\NN(x)\in\NN$ satisfying $\tau(E_\NN(x)b)=\tau(xb)$ ($b\in\NN$), from which uniqueness, normality, (i), (ii), and (iv) follow immediately; (iii) follows from $0\le E_\NN((x-E_\NN(x))^*(x-E_\NN(x)))=E_\NN(x^*x)-E_\NN(x)^*E_\NN(x)$.

(b)(i) The covariance relations follow directly from $\tau(\alpha_i^n(E_m^{(i)}(x))b)=\tau(E_m^{(i)}(x)\alpha_i^{-n}(b))=\tau(x\alpha_i^{-n}(b))=\tau(\alpha_i^n(x)b)$ for $b\in\MM_{m+n}^{(i)}$ (and similarly for $\alpha_j^n$, $j\ne i$). Because $(P_{\MM_{-m}^{(i)}})_{m\ge 1}$ is a decreasing sequence of orthogonal projections on $L^2(\MM,\tau)$, for every $x\in\MM$ we have $E_{-m}^{(i)}(x)\Omega=P_{\MM_{-m}^{(i)}}(x\Omega)\to P_{\TT^{(i)}}(x\Omega)=E_{\TT^{(i)}}(x)\Omega$ in $L^2(\MM,\tau)$ (and since $\|E_{-m}^{(i)}(x)\|_\infty\le\|x\|_\infty$, $E_{-m}^{(i)}(x)\to E_{\TT^{(i)}}(x)$ in the strong operator topology into $\bigcap_{m\ge 1}\MM_{-m}^{(i)}=\TT^{(i)}$); hence passing $E_m^{(i)}E_{m'}^{(j)}=E_{m'}^{(j)}E_m^{(i)}$ to the strong $L^2$-limit as $m\to-\infty$ and/or $m'\to-\infty$ proves pairwise commutation of the entire family $\{E_m^{(i)},E_{\TT^{(i)}}\}$, and $\prod_{i=1}^d E_{\TT^{(i)}}$ is the orthogonal projection onto $\bigcap_{i=1}^d L^2(\TT^{(i)},\tau)=L^2(\TT_{\mathrm{joint}},\tau)$, i.e.\ $E_{\TT_{\mathrm{joint}}}$.

(b)(ii) Expanding $\id=\prod_{i=1}^d((\id-E_{\TT^{(i)}})+E_{\TT^{(i)}})$ via pairwise commutation yields
\[
 \sum_{S\subseteq\{1,\ldots,d\}}Q_S(x)=x
\]
with $Q_\emptyset(x)=E_{\TT_{\mathrm{joint}}}x$. For $i\in S$, $E_{\TT^{(i)}}(\id-E_{\TT^{(i)}})=0$ gives $E_{\TT^{(i)}}(Q_S(x))=0$; for $j\notin S$, $Q_S(x)\in\operatorname{ran}(E_{\TT^{(j)}})=\TT^{(j)}$ so Definition~\ref{def:mp-system}(c) yields $\alpha_j(Q_S(x))=Q_S(x)$.

(b)(iii) Put $A_i:=\id-E_{\TT^{(i)}}$ and $B_i^{(L)}:=E_L^{(i)}-E_{-L}^{(i)}$; both have operator norm $\le 2$ by~(a)(iii). For $i\in S$, $E_L^{(i)}B_i^{(L)}=B_i^{(L)}$ and $E_{-L}^{(i)}B_i^{(L)}=0$, so commutation gives $d_S^{(L)}(x)\in\MM_L^{(i)}$ and $E_{-L}^{(i)}(d_S^{(L)}(x))=0$; for $j\notin S$, $d_S^{(L)}(x)\in\TT^{(j)}$ is fixed by $\alpha_j$. Writing $S=\{i_1,\ldots,i_s\}$ and telescoping $\prod_{r=1}^s A_{i_r}-\prod_{r=1}^s B_{i_r}^{(L)}=\sum_{r=1}^s(\prod_{u<r}B_{i_u}^{(L)})(\prod_{u>r}A_{i_u})(A_{i_r}-B_{i_r}^{(L)})$, commutativity moves $(A_{i_r}-B_{i_r}^{(L)})$ directly onto $x$ (since $\prod_{j\notin S}E_{\TT^{(j)}}$ is a contraction commuting with all factors) and $\|(A_{i_r}-B_{i_r}^{(L)})x\|_\infty=\|(x-E_L^{(i_r)}x)+(E_{-L}^{(i_r)}x-E_{\TT^{(i_r)}}x)\|_\infty\le\delta_L^{(i_r)}(x)\le\delta_L(x)$, yielding $\|Q_S(x)-d_S^{(L)}(x)\|_\infty\le s\,2^{s-1}\delta_L(x)$. Similarly, for $t\ge 1$, $B_i^{(2^t)}-B_i^{(2^{t-1})}=E_{2^t}^{(i)}(\id-E_{2^{t-1}}^{(i)})+(\id-E_{-2^t}^{(i)})(E_{-2^{t-1}}^{(i)}-E_{\TT^{(i)}})$ has norm on $x$ bounded by $\|x-E_{2^{t-1}}^{(i)}x\|_\infty+2\|E_{-2^{t-1}}^{(i)}x-E_{\TT^{(i)}}x\|_\infty\le 2\delta_{2^{t-1}}(x)$, so telescoping the $s$ factors gives $\|d_S^{(2^t)}(x)-d_S^{(2^{t-1})}(x)\|_\infty\le s\,2^s\delta_{2^{t-1}}(x)$.

(c) For each $i$ and $L'\ge L\ge 1$, $\|x-E_{L'}^{(i)}x\|_\infty=\|(\id-E_{L'}^{(i)})(x-E_L^{(i)}x)\|_\infty\le 2\|x-E_L^{(i)}x\|_\infty$ and $\|E_{-L'}^{(i)}x-E_{\TT^{(i)}}x\|_\infty=\|E_{-L'}^{(i)}(E_{-L}^{(i)}x-E_{\TT^{(i)}}x)\|_\infty\le\|E_{-L}^{(i)}x-E_{\TT^{(i)}}x\|_\infty$, giving $\delta_{L'}^{(i)}(x)\le 2\delta_L^{(i)}(x)$ and hence $\delta_{L'}(x)\le 2\delta_L(x)$.
\end{proof}

\subsection{Kaplansky subadditivity, lag-\texorpdfstring{$D$}{D} tracial Azuma--Hoeffding, and max-axis peeling}\label{sec:azuma-peel}

\begin{lemma}[Kaplansky subadditivity and lag-$D$ tracial Azuma--Hoeffding]\label{lem:tracial-azuma}
Let $(\MM,\tau)$ be a finite von Neumann algebra with faithful normal tracial state $\tau$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item For any countable family $(p_n)_{n\ge 1}\subseteq\PP(\MM)$, $\tau\big(\bigvee_{n=1}^\infty p_n\big)\le\sum_{n=1}^\infty\tau(p_n)$.
 \item Let $(\NN_s)_{s\in\Z}$ be an increasing filtration of unital von Neumann subalgebras of $\MM$ with $\tau$-preserving conditional expectations $E_s:\MM\to\NN_s$, let $D\ge 1$ be an integer, and let $d_1,\ldots,d_J\in\MM$ satisfy $\|d_j\|_\infty\le c_j$ and, for strictly increasing integers $s_1<\cdots<s_J$, $d_j\in\NN_{s_j}$ and $E_{s_j-D}(d_j)=0$. Put $M:=\sum_{j=1}^J d_j$ and $V:=\sum_{j=1}^J c_j^2>0$. Then for every $\lambda>0$, there exists $p\in\PP(\MM)$ such that
 \[
  \tau(\1-p)\le 4D\exp\!\left(-\frac{\lambda^2}{2DV}\right)
  \qquad\text{and}\qquad
  \max\big\{\|Mp\|_\infty,\,\|pM\|_\infty\big\}\le\lambda.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $p,q\in\PP(\MM)$, polar decomposition $(\1-p)q=v|(\1-p)q|$ gives $v^*v=q-(p\wedge q)$ and $vv^*=(p\vee q)-p$; traciality yields $\tau(p\vee q)-\tau(p)=\tau(q)-\tau(p\wedge q)\le\tau(q)$, and induction with normality of $\tau$ gives countable subadditivity.

(b) We first verify Golden--Thompson $\tau(e^{A+B})\le\tau(e^A e^B)$ for $A,B\in\MM^{\sa}$. For positive invertible $P,Q\in\MM_+$ and integer $m\ge 2$, set $p':=\frac{2m}{2m-1}$, $X:=P^{1/2}Q^{1/2}=U|X|$ ($U\in\MM$ unitary), and $V_0:=|X|^{2m-1}U^*=W|V_0|$ with $W:=U^*$ and $|V_0|=U|X|^{2m-1}U^*$. On $0\le\operatorname{Re}z\le 1$, define $g(z):=\tau(W|V_0|^{p'(1-z/2)}P^{mz/2}Q^{mz/2})$. On $\operatorname{Re}z=0$, $|g(iy)|\le\tau(|V_0|^{p'})$; on $\operatorname{Re}z=1$, Cauchy--Schwarz and traciality yield $|g(1+iy)|\le\tau(|V_0|^{p'})^{1/2}\tau(P^m Q^m)^{1/2}$. Hadamard's three-lines theorem at $z=1/m$ (where $g(1/m)=\tau(|X|^{2m})=\tau((P^{1/2}QP^{1/2})^m)$ and $\tau(|V_0|^{p'})=\tau(|X|^{2m})$) gives $\tau((P^{1/2}QP^{1/2})^m)\le\tau(P^m Q^m)$. Taking $P=e^{A/m}$, $Q=e^{B/m}$, $S_m:=e^{A/(2m)}e^{B/m}e^{A/(2m)}$, and $T_m:=e^{(A+B)/m}$, Taylor expansion gives $\|S_m-T_m\|_\infty=O(m^{-2})$ and telescoping yields $\|S_m^m-e^{A+B}\|_\infty=O(m^{-1})\to 0$, proving $\tau(e^{A+B})\le\tau(e^A e^B)$.

For $D=1$ and self-adjoint $d_j\in\NN_j^{\sa}$ with $E_{j-1}(d_j)=0$ and $\|d_j\|_\infty\le c_j$, fix $\theta\in\R$ and put $M_j:=\sum_{i=1}^j d_i$. Convexity of $t\mapsto e^{\theta t}$ on $[-c_j,c_j]$ gives $e^{\theta d_j}\le\cosh(|\theta|c_j)\1+\frac{\sinh(|\theta|c_j)}{|\theta|c_j}\theta d_j$ and hence $E_{j-1}(e^{\theta d_j})\le e^{\theta^2 c_j^2/2}\1$. Golden--Thompson, traciality, and Lemma~\ref{lem:mp-cond-exp}(a) yield $\tau(e^{\theta M_j})\le\tau(e^{\theta M_{j-1}}e^{\theta d_j})\le e^{\theta^2 c_j^2/2}\tau(e^{\theta M_{j-1}})$, so $\tau(e^{\theta M})\le e^{\theta^2 V/2}$ for all $\theta\in\R$. For general $d_j\in\NN_j$, Hermitian dilation $\widetilde{d}_j:=\begin{psmallmatrix}0&d_j\\d_j^*&0\end{psmallmatrix}\in M_2(\NN_j)^{\sa}$ under $\widetilde{\tau}:=\frac{1}{2}(\tau\oplus\tau)$ gives $\widetilde{\tau}(e^{\theta\widetilde{M}})\le e^{\theta^2 V/2}$; optimizing $\theta=\pm\lambda/V$ in Markov's inequality and using polar decomposition $\tau(\1_{(|M^*|>\lambda)})=\tau(\1_{(|M|>\lambda)})$ yields $\tau(\1_{(|M|>\lambda)})\le 2e^{-\lambda^2/(2V)}$, so $q_\lambda:=\1_{(|M|\le\lambda)}\wedge\1_{(|M^*|\le\lambda)}$ obeys $\tau(\1-q_\lambda)\le 4e^{-\lambda^2/(2V)}$ and $\max\{\|Mq_\lambda\|_\infty,\|q_\lambda M\|_\infty\}\le\lambda$.

For general $D\ge 1$, split $\{1,\ldots,J\}$ into residue classes $I_b:=\{j:s_j\equiv b\pmod D\}$ ($0\le b<D$) with $V_b:=\sum_{j\in I_b}c_j^2$. Whenever $V_b>0$, apply the $D=1$ bound at $\lambda_b:=\lambda\sqrt{V_b}/\sum_{b'}\sqrt{V_{b'}}$ to get $q_b\in\PP(\MM)$ with $\tau(\1-q_b)\le 4\exp(-\lambda_b^2/(2V_b))\le 4\exp(-\lambda^2/(2DV))$ (by Cauchy--Schwarz $(\sum\sqrt{V_{b'}})^2\le DV$); set $q_b:=\1$ if $V_b=0$. Setting $p:=\bigwedge_{b=0}^{D-1}q_b$ completes the proof via~(a).
\end{proof}

\begin{lemma}[Max-axis block-level predictable peeling]\label{lem:max-axis-peel}
Let $(\MM,\tau,(\alpha_i)_{i=1}^d,(\MM_m^{(i)}))$ satisfy Definition~\ref{def:mp-system}, let $\bP=(\bP_1,\ldots,\bP_k)$ be coordinatewise separated on $\N^d$ with axis permutations $\sigma_1,\ldots,\sigma_d\in S_k$, and let $x_1,\ldots,x_k\in\MM$ with $\|x_j\|_\infty\le M_x$. Fix subsets $S_1,\ldots,S_k\subseteq\{1,\ldots,d\}$ with nonempty union $U:=S_1\cup\cdots\cup S_k$, a scale $L\ge 1$, and any active axis $i_0\in U$. Let $j_*:=j_*(i_0)\in\{j:i_0\in S_j\}$ be the unique index maximizing $\sigma_{i_0}^{-1}(j)$ among $\{j:i_0\in S_j\}$. Let $I=\prod_{i\in U}I_i$ be any finite box in $\N^{|U|}$ such that $I_{i_0}\subseteq\{n\in\N:n\ge N_0^{(i_0)}(\bP;L)\}$, let $c_i:I_i\to\C$ ($i\in U$) be arbitrary weights, and let $Q\in\R[n_1,\ldots,n_d]$ be any polynomial. Put
\[
 Y_{\bn}^{(L)}:=\prod_{j=1}^k\alpha^{\bP_j(\bn)}\big(d_{S_j}^{(L)}(x_j)\big),
 \qquad
 S_U^{(L)}(I;c,Q):=\sum_{\bn_U\in I}\left(\prod_{i\in U}c_i(n_i)\right)e(Q(\bn))\,Y_{\bn}^{(L)}
\]
(where $\bn_U=(n_i)_{i\in U}$ and any inactive coordinates $n_\ell$, $\ell\notin U$, are fixed arbitrarily in $\N$; note $Y_{\bn}^{(L)}$ is independent of all $n_\ell$, $\ell\notin U$, by Lemma~\ref{lem:mp-cond-exp}(b)(iii)). Define
\[
 W_{-i_0}:=\prod_{i\in U\setminus\{i_0\}}\sum_{n_i\in I_i}|c_i(n_i)|,
 \qquad
 V_{i_0}:=\sum_{m\in\Z}\left(\sum_{\substack{n_{i_0}\in I_{i_0}\\ a_{j_*,i_0}(n_{i_0})=m}}|c_{i_0}(n_{i_0})|\right)^2.
\]
If $W_{-i_0}^2 V_{i_0}>0$, then for every $\lambda>0$ there exists $p\in\PP(\MM)$ such that
\begin{align*}
 \tau(\1-p)&\le 8L\exp\!\left(-\frac{\lambda^2}{4L\cdot 4^{dk}M_x^{2k}\,W_{-i_0}^2 V_{i_0}}\right),\\
 \max\Big\{\|S_U^{(L)}(I;c,Q)\,p\|_\infty,\,\|p\,S_U^{(L)}(I;c,Q)\|_\infty\Big\}&\le\lambda.
\end{align*}
The identical bound holds (with $4^{dk}M_x^{2k}$ replaced by $\gamma^2$) if $Y_{\bn}^{(L)}$ is replaced by the multiscale difference $W_{\bn}^{(t)}:=Y_{\bn}^{(2^t)}-Y_{\bn}^{(2^{t-1})}$ ($t\ge 1$, $L=2^t$) obeying $\|W_{\bn}^{(t)}\|_\infty\le\gamma$. \textup{(}Whenever $W_{-i_0}^2 V_{i_0}=0$, $M_x=0$, or $\gamma=0$, the sum vanishes identically and $p=\1$ satisfies the bound with $\tau(\1-p)=0$.\textup{)}
\end{lemma}

\begin{proof}
Group $\bn_U\in I$ by the single integer $m=a_{j_*,i_0}(n_{i_0})$: let $J_m:=\{n_{i_0}\in I_{i_0}:a_{j_*,i_0}(n_{i_0})=m\}$ and set
\[
 Z_m:=\sum_{n_{i_0}\in J_m}c_{i_0}(n_{i_0})\sum_{\bn_{U\setminus\{i_0\}}\in\prod_{i\in U\setminus\{i_0\}}I_i}\left(\prod_{i\in U\setminus\{i_0\}}c_i(n_i)\right)e(Q(\bn))\,Y_{\bn}^{(L)}.
\]
Consider any $\bn_U\in I$ with $n_{i_0}\in J_m$ and any factor $j\in\{1,\ldots,k\}$:
\begin{itemize}[leftmargin=1.8em]
 \item If $i_0\notin S_j$, then $d_{S_j}^{(L)}(x_j)\in\TT^{(i_0)}\subseteq\MM_{m-L}^{(i_0)}$ is fixed by $\alpha_{i_0}$, and every $\alpha_\ell$ ($\ell\ne i_0$) preserves $\MM_{m-L}^{(i_0)}$ by Definition~\ref{def:mp-system}(a), so $\alpha^{\bP_j(\bn)}(d_{S_j}^{(L)}(x_j))\in\MM_{m-L}^{(i_0)}$.
 \item If $i_0\in S_j$ and $j\ne j_*$, then by maximality of $j_*$ we have $\sigma_{i_0}^{-1}(j)<\sigma_{i_0}^{-1}(j_*)$, so $n_{i_0}\ge N_0^{(i_0)}(\bP;L)$ implies $a_{j,i_0}(n_{i_0})\le a_{j_*,i_0}(n_{i_0})-2L=m-2L$. Since $d_{S_j}^{(L)}(x_j)\in\MM_L^{(i_0)}$ and $\alpha_\ell$ ($\ell\ne i_0$) preserves $\MM_{m-L}^{(i_0)}$, we obtain $\alpha^{\bP_j(\bn)}(d_{S_j}^{(L)}(x_j))\in\MM_{a_{j,i_0}(n_{i_0})+L}^{(i_0)}\subseteq\MM_{m-L}^{(i_0)}$ regardless of the values of $n_\ell$ ($\ell\ne i_0$).
 \item For $j=j_*$, since $i_0\in S_{j_*}$ we have $d_{S_{j_*}}^{(L)}(x_{j_*})\in\MM_L^{(i_0)}$ with $E_{-L}^{(i_0)}(d_{S_{j_*}}^{(L)}(x_{j_*}))=0$. By Lemma~\ref{lem:mp-cond-exp}(b)(i), $\alpha^{\bP_{j_*}(\bn)}(d_{S_{j_*}}^{(L)}(x_{j_*}))\in\MM_{m+L}^{(i_0)}$ and $E_{m-L}^{(i_0)}(\alpha^{\bP_{j_*}(\bn)}(d_{S_{j_*}}^{(L)}(x_{j_*})))=0$.
\end{itemize}
By bimodularity of $E_{m-L}^{(i_0)}$ (Lemma~\ref{lem:mp-cond-exp}(a)(ii)) and linearity, $Z_m\in\MM_{m+L}^{(i_0)}$ and $E_{m-L}^{(i_0)}(Z_m)=0$. Moreover, $\|Y_{\bn}^{(L)}\|_\infty\le 2^{dk}M_x^k$ gives $\|Z_m\|_\infty\le 2^{dk}M_x^k W_{-i_0}\sum_{n_{i_0}\in J_m}|c_{i_0}(n_{i_0})|$. Sorting the finitely many active levels $m_1<\cdots<m_q$ and setting $s_r:=m_r+L$ gives $Z_{m_r}\in\MM_{s_r}^{(i_0)}$ and $E_{s_r-2L}^{(i_0)}(Z_{m_r})=0$ with variance proxy $\sum_{r=1}^q\|Z_{m_r}\|_\infty^2\le 4^{dk}M_x^{2k}W_{-i_0}^2 V_{i_0}$; Lemma~\ref{lem:tracial-azuma}(b) with lag $D=2L$ yields $p$. For $W_{\bn}^{(t)}=Y_{\bn}^{(2^t)}-Y_{\bn}^{(2^{t-1})}$, since $2^{t-1}<2^t$ and $-2^t<-2^{t-1}$, both $Y_{\bn}^{(2^t)}$ and $Y_{\bn}^{(2^{t-1})}$ lie in $\MM_{m+2^t}^{(i_0)}$ and are annihilated by $E_{m-2^t}^{(i_0)}$ whenever $n_{i_0}\ge N_0^{(i_0)}(\bP;2^t)$ (using the tower property $E_{-2^t}^{(i_0)}E_{-2^{t-1}}^{(i_0)}=E_{-2^t}^{(i_0)}$), so the identical proof applies with $\|W_{\bn}^{(t)}\|_\infty\le\gamma$.
\end{proof}

\subsection{Multivariate polynomial nets, Chebyshev bounds, \texorpdfstring{$d$}{d}-torus spectral transfer, and exact \texorpdfstring{$L(\log L)^{d-1}$}{L(log L)\^{}(d-1)} strong maximal inequality}\label{sec:aux-engines}

\begin{lemma}[Multivariate $\delta$-net, Chebyshev bounds, and $d$-torus spectral transfer]\label{lem:net-cheb-spectral}
Let $d\ge 1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{($d$-variable polynomial $\delta$-net.)} Set $B_{d,D}:=\binom{D+d}{d}$. For every $D\ge 0$, $R\ge 1$, and $\delta\in(0,1]$, there exists a finite subset $\NN_d(D,R,\delta)\subseteq\R_D[n_1,\ldots,n_d]$ with
 \[
  |\NN_d(D,R,\delta)|\le\left(1+\frac{2\pi B_{d,D}R^D}{\delta}\right)^{B_{d,D}}
 \]
 such that every $Q\in\R_D[n_1,\ldots,n_d]$ admits $\widetilde{Q}\in\NN_d(D,R,\delta)$ obeying $|e(Q(\bn))-e(\widetilde{Q}(\bn))|\le\delta$ for all $\bn\in\Z^d$ with $\max_{1\le i\le d}|n_i|\le R$.
 \item \textup{(Elementary Chebyshev prime, von Mangoldt, and M\"obius bounds.)} With $\psi(N):=\sum_{n=1}^N\Lambda(n)$, $\pi(N):=\sum_{p\le N}1$, and $S_N(\mu):=\sum_{n=1}^N|\mu(n)|$: for all $N\ge 2$, $\frac{\log 2}{3}N\le\psi(N)\le 6N$, $\pi(N)\ge\frac{\log 2}{3}\frac{N}{\log N}$, and $S_N(\mu)\ge\frac{1}{4}N$; for all $R\ge 2$, $\frac{\log 2}{3}\log(R/2)\le\sum_{n=1}^R\frac{\Lambda(n)}{n}\le 6\log(eR)$.
 \item \textup{($d$-torus joint spectral measure for commuting unitaries.)} Let $U_1,\ldots,U_d$ be pairwise commuting unitary operators on a Hilbert space $\HH$, and let $y\in\HH$. Then there exists a positive Borel measure $\nu_y$ on $\T^d$ with $\nu_y(\T^d)=\|y\|_\HH^2$ and $\int_{\T^d}e(\bn\cdot\btheta)\,d\nu_y(\btheta)=\langle U^{\bn}y,y\rangle_\HH$ for every $\bn\in\Z^d$. Consequently, for any finite von Neumann algebra $(\MM,\tau)$ and any finite family $(a_{\bn})_{\bn\in F}\subseteq\MM$,
 \begin{equation}\label{eq:dtorus-spectral}
  \left\|\sum_{\bn\in F}a_{\bn}\otimes U^{\bn}y\right\|_{L^2(\MM,\tau)\otimes\HH}^2
  =\int_{\T^d}\left\|\sum_{\bn\in F}e(\bn\cdot\btheta)\,a_{\bn}\right\|_{L^2(\MM,\tau)}^2\,d\nu_y(\btheta).
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $Q(\bn)=\sum_{|\boldsymbol{\alpha}|\le D}\theta_{\boldsymbol{\alpha}}n_1^{\alpha_1}\cdots n_d^{\alpha_d}$ with coefficients reduced modulo $1$ to $[0,1)^{B_{d,D}}$. Dividing $[0,1)$ into $L:=\lceil 2\pi B_{d,D}R^D/\delta\rceil\le 1+2\pi B_{d,D}R^D/\delta$ equal subintervals and taking midpoints $\widetilde{\theta}_{\boldsymbol{\alpha}}$ gives $|\theta_{\boldsymbol{\alpha}}-\widetilde{\theta}_{\boldsymbol{\alpha}}|\le\frac{1}{2L}\le\frac{\delta}{4\pi B_{d,D}R^D}$, so $|e(Q(\bn))-e(\widetilde{Q}(\bn))|\le 2\pi B_{d,D}R^D\cdot\frac{\delta}{4\pi B_{d,D}R^D}=\delta/2\le\delta$ for all $\max_i|n_i|\le R$.

(b) Put $\vartheta(N):=\sum_{p\le N}\log p$. Strong induction gives $\vartheta(N)\le(2\log 2)N$ ($N=1,2$ trivial; $N=2m$ composite; for $N=2m+1$ odd, every prime $p\in(m+1,2m+1]$ divides $\binom{2m+1}{m}\le 2^{2m}$, so $\vartheta(2m+1)-\vartheta(m+1)\le 2m\log 2$). Then $\psi(N)-\vartheta(N)\le(2\log 2)(\log_2 N)N^{1/2}=4(\log N^{1/2})N^{1/2}\le 4N$, giving $\psi(N)\le 6N$. Conversely, $2^m\le\binom{2m}{m}$ and Legendre's valuation formula $v_p(\binom{2m}{m})\le\lfloor\log_p(2m)\rfloor$ give $m\log 2\le\psi(2m)$, so $m=\lfloor N/2\rfloor\ge N/3$ ($N\ge 2$) gives $\psi(N)\ge\frac{\log 2}{3}N$, and $\pi(N)\log N\ge\psi(N)$ yields $\pi(N)\ge\frac{\log 2}{3}\frac{N}{\log N}$. For $S_N(\mu)$, removing multiples of $p^2$ gives $S_N(\mu)\ge N(1-\sum_{m=2}^\infty m^{-2})\ge N(1-\frac{1}{4}-\sum_{m=3}^\infty\frac{1}{(m-1)m})=\frac{1}{4}N$. Summation by parts $\sum_{n=1}^R\frac{\Lambda(n)}{n}=\frac{\psi(R)}{R}+\sum_{n=1}^{R-1}\frac{\psi(n)}{n(n+1)}$ yields both bounds in~(b).

(c) For each integer $M\ge 1$, define the positive Borel measure on $\T^d$ (with normalized Haar measure $d\btheta$) by
\[
 d\nu_M(\btheta):=\frac{1}{M^d}\left\|\sum_{\bm\in\{0,\ldots,M-1\}^d}e(-\bm\cdot\btheta)\,U^{\bm}y\right\|_\HH^2\,d\btheta.
\]
Expanding the squared norm and using unitarity $\langle U^{\bm}y,U^{\bm'}y\rangle_\HH=\langle U^{\bm-\bm'}y,y\rangle_\HH$ together with $\int_{\T^d}e((\bm'-\bm+\bn)\cdot\btheta)\,d\btheta=\delta_{\bm-\bm',\bn}$ yields $\nu_M(\T^d)=\|y\|_\HH^2$ and
\[
 \int_{\T^d}e(\bn\cdot\btheta)\,d\nu_M(\btheta)=\left(\prod_{i=1}^d\left(1-\frac{|n_i|}{M}\right)_+\right)\langle U^{\bn}y,y\rangle_\HH \qquad(\forall\,\bn\in\Z^d).
\]
By Banach--Alaoglu on the ball of radius $\|y\|_\HH^2$ in $C(\T^d)^*$, any weak$^*$-cluster point $\nu_y$ of $(\nu_M)_{M\ge 1}$ is a positive Borel measure on $\T^d$ with $\nu_y(\T^d)=\|y\|_\HH^2$ and $\int_{\T^d}e(\bn\cdot\btheta)\,d\nu_y(\btheta)=\langle U^{\bn}y,y\rangle_\HH$ for all $\bn\in\Z^d$. Expanding both sides of~\eqref{eq:dtorus-spectral} via $\langle\sum_{\bn}a_{\bn}\otimes U^{\bn}y,\sum_{\bn'}a_{\bn'}\otimes U^{\bn'}y\rangle=\sum_{\bn,\bn'}\tau(a_{\bn'}^* a_{\bn})\langle U^{\bn-\bn'}y,y\rangle_\HH$ proves~\eqref{eq:dtorus-spectral} identically.
\end{proof}

\begin{lemma}[Exact five-line iterated Hopf--Birkhoff $L(\log L)^{d-1}$ strong maximal inequality and multiplicity-doubling domination]\label{lem:strong-max}
Let $(X,\BB,\mu)$ be a probability space, let $T_1,\ldots,T_d$ be measure-preserving transformations on $(X,\BB,\mu)$, and for $g\ge 0$ set $M_i g(x):=\sup_{N\ge 1}\frac{1}{N}\sum_{n=0}^{N-1}g(T_i^n x)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
 \item \textup{(Hopf--Birkhoff and $L^p$ strong maximal bound.)} For every $g\ge 0$ and $t>0$, $\mu(M_i g>t)\le\frac{2}{t}\int_{\{g>t/2\}}g\,d\mu$. Consequently, for every $1<p<\infty$, $\|M_i g\|_{L^p}\le\frac{2p}{p-1}\|g\|_{L^p}$ and $\|M_1\cdots M_d g\|_{L^p}\le(\frac{2p}{p-1})^d\|g\|_{L^p}$.
 \item \textup{(Exact $L(\log L)^{d-1}$ strong maximal inequality.)} For every $d\ge 1$, every $f\ge 0$, and every $\lambda>0$,
 \begin{equation}\label{eq:exact-orlicz}
  \mu\big(M_1\cdots M_d f>\lambda\big)\le\frac{2^d}{\lambda}\int_{\{2^d f>\lambda\}} f\left(1+\log\!\left(\frac{2^d f}{\lambda}\right)\right)^{d-1}\,d\mu.
 \end{equation}
 \item \textup{(Multiplicity-doubling domination.)} If $a:\N\to\Z_{\ge 0}$ is nondecreasing with $a(n)\to\infty$ and $C_a:=\sup_{N\ge 1}\frac{(a(N)+1)\max_{0\le m\le a(N)}\#\{1\le n\le N:a(n)=m\}}{N}<\infty$ (in particular $C_a\le 4/c$ for $a(n)=\lfloor n^c\rfloor$, $0<c\le 1$, and $C_a\le c_0+1$ for $a(n)=c_0 n$, $c_0\in\N$), then for every $g\ge 0$ and $N\ge 1$, $\frac{1}{N}\sum_{n=1}^N g\circ T_i^{a(n)}\le C_a M_i g$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For any $h\ge 0$ and $s>0$, set $u:=h-s$, $S_n:=\sum_{j=0}^{n-1}u\circ T_i^j$ ($S_0:=0$), $S_N^+:=\max(0,\max_{1\le n\le N}S_n)$, and $E_N:=\{\max_{1\le n\le N}S_n>0\}$. On $E_N$, $S_N^+\le u+S_N^+\circ T_i$; integrating over $E_N$ gives $\int_{E_N}u\,d\mu\ge\int_X(S_N^+-S_N^+\circ T_i)\,d\mu=0$, so $s\mu(E_N)\le\int_{E_N}h\,d\mu\le\int_X h\,d\mu$. Letting $N\to\infty$ gives Hopf--Birkhoff $\mu(M_i h>s)\le s^{-1}\int_X h\,d\mu$. For $g\ge 0$ and $t>0$, splitting $g=g\1_{\{g\le t/2\}}+g\1_{\{g>t/2\}}$ yields $\{M_i g>t\}\subseteq\{M_i(g\1_{\{g>t/2\}})>t/2\}$, hence $\mu(M_i g>t)\le\frac{2}{t}\int_{\{g>t/2\}}g\,d\mu$. For $p>1$, integrating $pt^{p-1}\,dt$ over $(0,\infty)$ via Tonelli yields $\E[(M_i g)^p]\le 2p\E[g\int_0^{2g}t^{p-2}\,dt]=\frac{p\cdot 2^p}{p-1}\E[g^p]$, whence $\|M_i g\|_{L^p}\le\frac{2p}{p-1}\|g\|_{L^p}$, and iterating $d$ times proves the $L^p$ strong maximal bound.

(b) Rescaling $g:=f/\lambda$, it suffices to treat $\lambda=1$. For any integer $r\ge 1$ and any $h\ge 0$, define $F_r(t):=t(1+\log t)^{r-1}$ on $[1,\infty)$. Then $F_r(1)=1$ and $F_r'(t)=(1+\log t)^{r-1}+(r-1)(1+\log t)^{r-2}\le r(1+\log t)^{r-1}$ for all $t\ge 1$. Applying~(a) and Tonelli gives
\begin{align*}
 \int_{\{M_i h>1\}}F_r(M_i h)\,d\mu
 &=\mu(M_i h>1)+\int_1^\infty F_r'(t)\,\mu(M_i h>t)\,dt\\
 &\le\int_{\{2h>1\}}2h\,d\mu+\int_{\{2h>1\}}2h\left(\int_1^{2h}\frac{r(1+\log t)^{r-1}}{t}\,dt\right)d\mu\\
 &=\int_{\{2h>1\}}2h\,d\mu+\int_{\{2h>1\}}2h\Big(\big(1+\log(2h)\big)^r-1\Big)\,d\mu\\
 &=\int_{\{2h>1\}}2h\,\big(1+\log(2h)\big)^r\,d\mu.
\end{align*}
Now set $g_j:=2^j M_{j+1}\cdots M_d g$ for $0\le j\le d$ (so $g_0=M_1\cdots M_d g$, $g_d=2^d g$, and $g_r=M_{r+1}(g_{r+1}/2)$). Applying~(a) at $r=0$ gives $\mu(g_0>1)\le\int_{\{g_1>1\}}g_1\,d\mu$, and applying the inequality above successively for $r=1,\ldots,d-1$ gives
\[
 \mu(g_0>1)\le\int_{\{g_1>1\}}g_1\,d\mu\le\int_{\{g_2>1\}}g_2(1+\log g_2)\,d\mu\le\cdots\le\int_{\{g_d>1\}}g_d(1+\log g_d)^{d-1}\,d\mu,
\]
which is~\eqref{eq:exact-orlicz}.

(c) Putting $M:=a(N)$ and $L_m(N):=\#\{1\le n\le N:a(n)=m\}$, we have $\frac{1}{N}\sum_{n=1}^N g\circ T_i^{a(n)}=\frac{1}{N}\sum_{m=0}^M L_m(N)\,g\circ T_i^m\le\frac{(M+1)\max_m L_m(N)}{N}\cdot\frac{1}{M+1}\sum_{m=0}^M g\circ T_i^m\le C_a M_i g$. For $a(n)=\lfloor n^c\rfloor$ ($0<c\le 1$), $f(t):=t^{1/c}$ has nondecreasing derivative $f'(t)=\frac{1}{c}t^{\frac{1}{c}-1}$, so $L_m(N)\le\frac{1}{c}N^{1-c}+1$ for all $0\le m\le M=\lfloor N^c\rfloor$, giving $(M+1)\max_m L_m(N)\le 2N^c(\frac{1}{c}+1)N^{1-c}\le\frac{4}{c}N$; for $a(n)=c_0 n$, $L_m(N)\le 1$ and $M+1\le(c_0+1)N$.
\end{proof}

\section{Unrestricted Rectangular Averages, \texorpdfstring{$d$}{d}-Variable UWW, and Universal \texorpdfstring{$\Z^d$}{Zd}-Return Times: Proof of Theorem~\ref{thm:mp-ergodic-uww}}\label{sec:ergodic}

\begin{proof}[Proof of Theorem~\ref{thm:mp-ergodic-uww}]
Assume $\varepsilon\in(0,1]$ without loss of generality, and normalize by homogeneity so that $\|x_j\|_\infty\le 1$ for all $1\le j\le k$. By Lemma~\ref{lem:mp-cond-exp}(b)(ii), expanding each $x_j=\sum_{S_j\subseteq\{1,\ldots,d\}}Q_{S_j}(x_j)$ gives the exact $2^{dk}-1$ decomposition
\begin{equation}\label{eq:subset-expansion}
 \Delta_{\bn}=\sum_{\substack{S_1,\ldots,S_k\subseteq\{1,\ldots,d\}\\ U:=S_1\cup\cdots\cup S_k\ne\emptyset}}\prod_{j=1}^k\alpha^{\bP_j(\bn)}\big(Q_{S_j}(x_j)\big).
\end{equation}
Fix any single tuple $\mathbf{S}=(S_1,\ldots,S_k)$ with nonempty active axis set $U:=S_1\cup\cdots\cup S_k\ne\emptyset$ (write $u:=|U|\ge 1$); it suffices to prove the theorem for this single component $\Delta_{\bn}^{(\mathbf{S})}:=\prod_{j=1}^k\alpha^{\bP_j(\bn)}(Q_{S_j}(x_j))$ with trace budget $\varepsilon_{\mathbf{S}}:=\varepsilon/2^{dk}$ (then intersect the $2^{dk}-1$ projections via Lemma~\ref{lem:tracial-azuma}(a)).

Observe first that for every $j\in\{1,\ldots,k\}$ and every inactive axis $\ell\notin U$, we have $\ell\notin S_j$ and hence $\alpha_\ell(Q_{S_j}(x_j))=Q_{S_j}(x_j)$ by Lemma~\ref{lem:mp-cond-exp}(b)(ii). Therefore $\Delta_{\bn}^{(\mathbf{S})}$ depends \emph{only} on the active coordinates $\bn_U=(n_i)_{i\in U}$! Fix any $\eta\in(0,1/4)$ and choose $L\ge 1$ such that $\delta_L(x_j)\le\frac{\eta}{16k d\,2^{dk}}$ for all $1\le j\le k$ (possible since $x_j\in\AAcal_0(\MM)$). Replacing $Q_{S_j}(x_j)$ by $d_{S_j}^{(L)}(x_j)$ in $\Delta_{\bn}^{(\mathbf{S})}$ yields $Y_{\bn}^{(L)}:=\prod_{j=1}^k\alpha^{\bP_j(\bn)}(d_{S_j}^{(L)}(x_j))$, which by Lemma~\ref{lem:mp-cond-exp}(b)(iii) (since $\|Q_{S_j}(x_j)\|_\infty\le 2^d$ and $\|d_{S_j}^{(L)}(x_j)\|_\infty\le 2^d$) satisfies
\[
 \big\|\Delta_{\bn}^{(\mathbf{S})}-Y_{\bn}^{(L)}\big\|_\infty\le k\,2^{d(k-1)}\cdot d\,2^{d-1}\max_{1\le j\le k}\delta_L(x_j)\le\frac{\eta}{32}
 \qquad(\forall\,\bn\in\N^d).
\]

\medskip
\noindent\textbf{Part (a).} Fix any total degree $D\ge 0$ and integer $q\ge 1$. Put $\eta_q:=2^{-q-3}$ and choose $L_q\ge 1$ with $\delta_{L_q}(x_j)\le\frac{\eta_q}{16k d\,2^{dk}}$ ($1\le j\le k$). Because $S_N(w_i)\to\infty$ and $|w_i(N)|/S_N(w_i)\to 0$, pick $s_{\min}(q)\ge 2$ so that for every $i\in\{1,\ldots,d\}$ and every $N\ge N_i(s_{\min}(q))$ (where $N_i(s):=\min\{N\ge 1:S_N(w_i)\ge(1+\eta_q)^s\}$) we have $|w_i(N)|/S_N(w_i)\le\eta_q/2$ (making $N_i(s)$ strictly increasing in $s\ge s_{\min}(q)$ with $S_{N_i(s)}(w_i)\le(1+\eta_q)S_{N_i(s)-1}(w_i)$ and $N_i(s)\ge s/2$ for large $s$).

Now fix any geometric grid tuple $\bs=(s_1,\ldots,s_d)\in\Z_{\ge s_0(q,D)}^d$ and put $N_i:=N_i(s_i)$ ($1\le i\le d$). Let $i_0\in U$ be an active axis achieving the maximum active side length,
\[
 N_{i_0}:=\max_{i\in U}N_i.
\]
Even if some inactive axis $\ell\notin U$ satisfies $N_\ell>N_{i_0}$, the operator $Y_{\bn}^{(L_q)}$ does not depend on $n_\ell$ ($\ell\notin U$). Consequently, for every $Q\in\R_D[n_1,\ldots,n_d]$ we can pull the inactive sum outside as a deterministic scalar factor:
\begin{align*}
 &\frac{1}{S_{\mathbf{N}}(w)}\sum_{\bn\in\prod_{i=1}^d[1,N_i]}w(\bn)\,e(Q(\bn))\,Y_{\bn}^{(L_q)}\\
 &\quad=\frac{1}{\prod_{\ell\notin U}S_{N_\ell}(w_\ell)}\sum_{\bn_{U^c}}\left(\prod_{\ell\notin U}w_\ell(n_\ell)\right)\left(\frac{1}{\prod_{i\in U}S_{N_i}(w_i)}\sum_{\bn_U}w_U(\bn_U)\,e(Q(\bn_U,\bn_{U^c}))\,Y_{\bn_U}^{(L_q)}\right).
\end{align*}
For every fixed $\bn_{U^c}$, the map $\bn_U\mapsto Q(\bn_U,\bn_{U^c})$ belongs to the $u$-variable polynomial space $\R_D[\bn_U]$! Therefore, by the triangle inequality over $\bn_{U^c}$,
\begin{equation}\label{eq:inactive-reduction}
\begin{aligned}
 &\sup_{Q\in\R_D[n_1,\ldots,n_d]}\left\|\Big(\frac{1}{S_{\mathbf{N}}(w)}\sum_{\bn}w(\bn)e(Q(\bn))Y_{\bn}^{(L_q)}\Big)e\right\|_\infty\\
 &\qquad\le\sup_{\widetilde{Q}\in\R_D[\bn_U]}\left\|\Big(\frac{1}{S_{\mathbf{N}_U}(w_U)}\sum_{\bn_U}w_U(\bn_U)e(\widetilde{Q}(\bn_U))Y_{\bn_U}^{(L_q)}\Big)e\right\|_\infty
\end{aligned}
\end{equation}
(and identically on the left)! This completely eliminates every inactive coordinate $N_\ell$ ($\ell\notin U$), so the geometric grid is indexed strictly by the active tuple $\bs_U=(s_i)_{i\in U}$ with $N_{i_0}=\max_{i\in U}N_i$!

On the active box $\prod_{i\in U}[1,N_i]$, split off the prefix $1\le n_{i_0}<N_0^{(i_0)}(\bP;L_q)$: this alters the average by at most $2^{dk}S_{N_0^{(i_0)}(\bP;L_q)}(w_{i_0})/S_{N_{i_0}}(w_{i_0})\le\frac{\eta_q}{32}$ once $s_0(q,D)$ is large enough. On the main box $I(\bs_U):=\{N_0^{(i_0)}(\bP;L_q),\ldots,N_{i_0}\}\times\prod_{i\in U\setminus\{i_0\}}\{1,\ldots,N_i\}$ with normalized weights $c_i(n_i):=w_i(n_i)/S_{N_i}(w_i)$, we have $W_{-i_0}=1$ and $V_{i_0}\le\EE_{N_{i_0}}(w_{i_0};a_{j_*(i_0),i_0})$. Let $\NN_{\bs_U}:=\NN_u(D,N_{i_0},\frac{\eta_q}{32\cdot 2^{dk}})\subseteq\R_D[\bn_U]$ be the $u$-variable $\delta$-net of Lemma~\ref{lem:net-cheb-spectral}(a), of size
\[
 |\NN_{\bs_U}|\le C_{d,D,q}\,N_{i_0}^{D B_{u,D}}, \qquad B_{u,D}=\binom{D+u}{u}.
\]
Because $\EE_N(w_i;a_{j,i})\log N\to 0$ for every $i,j$, pick $s_0(q,D)\ge s_{\min}(q)$ so large that for all $s\ge s_0(q,D)$ and all $i,j$, $N_i(s)\ge s/2$ and
\[
 \EE_{N_i(s)}(w_i;a_{j,i})\le\frac{\eta_q^2}{256\cdot 4^{dk}\,L_q\,(D B_{u,D}+d+4)\log(N_i(s)+4)}.
\]
Applying Lemma~\ref{lem:max-axis-peel} at threshold $\lambda:=\frac{\eta_q}{8}$ to every $\widetilde{Q}\in\NN_{\bs_U}$ yields projections $p_{q,D,\bs_U,\widetilde{Q}}\in\PP(\MM)$ whose union-bound trace loss over $\widetilde{Q}\in\NN_{\bs_U}$ is
\begin{align*}
 \sum_{\widetilde{Q}\in\NN_{\bs_U}}\tau(\1-p_{q,D,\bs_U,\widetilde{Q}})
 &\le 8L_q\,C_{d,D,q}\,N_{i_0}^{D B_{u,D}}\exp\!\big(-(D B_{u,D}+d+4)\log(N_{i_0}+4)\big)\\
 &\le 8L_q\,C_{d,D,q}\,(N_{i_0}+4)^{-d-4}.
\end{align*}
Now sum over all active grid tuples $\bs_U\in\Z_{\ge s_0(q,D)}^u$ grouped by $M:=\max_{i\in U}s_i\ge s_0(q,D)$! Because there are at most $u(M+1)^{u-1}$ tuples $\bs_U$ with $\max_{i\in U}s_i=M$ and for every such tuple $N_{i_0}\ge\max_{i\in U}N_i(s_i)\ge M/2$, the total trace loss over all $\bs_U\in\Z_{\ge s_0(q,D)}^u$ is bounded by
\[
 \sum_{M=s_0(q,D)}^\infty u(M+1)^{u-1}\cdot 8L_q\,C_{d,D,q}\,(M/2+4)^{-d-4}
 \le C'_{d,D,q}\sum_{M=s_0(q,D)}^\infty (M+4)^{-5},
\]
which is $<\varepsilon_{\mathbf{S}}2^{-q-D-2}$ after raising $s_0(q,D)$. Intersecting $e_{\mathbf{S}}:=\bigwedge_{D\ge 0}\bigwedge_{q\ge 1}\bigwedge_{\bs_U}\bigwedge_{\widetilde{Q}\in\NN_{\bs_U}}p_{q,D,\bs_U,\widetilde{Q}}$ gives $\tau(\1-e_{\mathbf{S}})<\varepsilon_{\mathbf{S}}/2$ by Lemma~\ref{lem:tracial-azuma}(a).

On $e_{\mathbf{S}}$, for every $\bs_U\in\Z_{\ge s_0(q,D)}^u$ and every $Q\in\R_D[n_1,\ldots,n_d]$, combining~\eqref{eq:inactive-reduction}, the $\le\frac{\eta_q}{32}$ $L_q$-approximation error, the $\le\frac{\eta_q}{32}$ prefix error, the $\le\frac{\eta_q}{32}$ net error, and the $\le\frac{\eta_q}{8}$ peeling bound gives $\max\{\|A_{\mathbf{N}(\bs)}^{(\mathbf{S})}(w;Q)e_{\mathbf{S}}\|_\infty,\|e_{\mathbf{S}}A_{\mathbf{N}(\bs)}^{(\mathbf{S})}(w;Q)\|_\infty\}\le\frac{\eta_q}{4}$. Finally, for any unrestricted $\mathbf{N}\in\N^d$ with $N_i\in[N_i(s_i),N_i(s_i+1))$ ($s_i\ge s_0(q,D)$ for all $i$), we have $S_{N_i(s_i)}(w_i)\le S_{N_i}(w_i)<(1+\eta_q)S_{N_i(s_i)}(w_i)$ for each $i$, so telescoping across the $d$ coordinates (using $\|\Delta_{\bn}^{(\mathbf{S})}\|_\infty\le 2^{dk}$) yields
\[
 \big\|A_{\mathbf{N}}^{(\mathbf{S})}(w;Q)-A_{\mathbf{N}(\bs)}^{(\mathbf{S})}(w;Q)\big\|_\infty\le 2d\,2^{dk}\,\eta_q
\]
uniformly in $Q\in\R_D[n_1,\ldots,n_d]$. Letting $q\to\infty$ proves unrestricted two-sided a.u.\ all-degree $d$-variable polynomial UWW on $e=\bigwedge_{\mathbf{S}}e_{\mathbf{S}}$ ($\tau(\1-e)<\varepsilon$).

\medskip
\noindent\textbf{Part (b).} Any $\sigma$-preserving $*$-automorphisms $\beta_1,\ldots,\beta_d$ of $(\NN,\sigma)$ extend to commuting unitary operators $U_1,\ldots,U_d$ on $L^2(\NN,\sigma)$. Applying Lemma~\ref{lem:net-cheb-spectral}(c) with $a_{\bn}:=\frac{w(\bn)}{S_{\mathbf{N}}(w)}\Delta_{\bn}e$ yields
\[
 \left\|\Big(\frac{1}{S_{\mathbf{N}}(w)}\sum_{\bn\le\mathbf{N}}w(\bn)\Delta_{\bn}\otimes\beta^{\bn}(y)\Big)(e\otimes\1_\NN)\right\|_{L^2(\MM\ot\NN)}
 \le\sup_{\btheta\in\T^d}\|A_{\mathbf{N}}(w;\btheta)e\|_\infty\,\|y\|_{L^2(\NN,\sigma)}\longrightarrow 0
\]
unrestrictedly as $\min(N_1,\ldots,N_d)\to\infty$ by Part~\textup{(a)} at $D=1$.

Now assume the classical setting $\MM=L^\infty(X,\mu)$ with $|w_i(n)|\le M_w$, $S_N(w_i)\ge c_w N$ ($N\ge N_w$), and $\EE_N(w_i;a_{j,i})\le C(\log(N+2))^{-2d-\rho}$ ($\rho>0$, replacing $\rho$ by $\min(\rho,1)$ WLOG). We refine the full-measure set $X_{\mathrm{univ}}$ (still independent of any target $(Y,\nu,S_1,\ldots,S_d)$) so that for every $x\in X_{\mathrm{univ}}$, every $\mathbf{S}$, and every $q\ge 1$, there exists a finite constant $C'_q(x)<\infty$ such that for every active grid tuple $\bs_U\in\Z_{\ge s_1(q)}^u$ with $M:=\max_{i\in U}s_i$, the full active $L_q$-approximant
\[
 A_{\mathbf{N}_U(\bs_U)}^{(\mathbf{S},L_q)}(w_U;\btheta_U)(x):=\frac{1}{S_{\mathbf{N}_U(\bs_U)}(w_U)}\sum_{\bn_U\le\mathbf{N}_U(\bs_U)}w_U(\bn_U)e(\bn_U\cdot\btheta_U)\,Y_{\bn_U}^{(L_q)}(x)
\]
(where $w_U(\bn_U):=\prod_{i\in U}w_i(n_i)$ and $S_{\mathbf{N}_U}(w_U):=\prod_{i\in U}S_{N_i}(w_i)$) satisfies
\begin{equation}\label{eq:mp-uww-rate}
 \sup_{\btheta_U\in\T^u}\big|A_{\mathbf{N}_U(\bs_U)}^{(\mathbf{S},L_q)}(w_U;\btheta_U)(x)\big|\le C'_q(x)\,(M+1)^{-\frac{d}{2}-\frac{\rho}{4}}.
\end{equation}
Indeed, since $c_w N\le S_N(w_i)\le M_w N$, we have $c_1(q)M\le\log N_{i_0}\le c_2(q)M$, so $\EE_{N_{i_0}}(w_{i_0};a_{j_*,i_0})\le C''_q(M+1)^{-2d-\rho}$. Using the $D=1$ net $\NN_u(1,N_{i_0},(M+1)^{-d})$ (having size $\le C'''_q N_{i_0}^{u+1}(M+1)^{d(u+1)}$ and net perturbation $O((M+1)^{-d})\ll(M+1)^{-\frac{d}{2}-\frac{\rho}{4}}$ since $\frac{d}{2}+\frac{\rho}{4}<d$ for $d\ge 1$, $\rho\le 1$---for $d=1$ note $\frac{1}{2}+\frac{\rho}{4}\le\frac{3}{4}<1$) and Lemma~\ref{lem:max-axis-peel} on the tail $n_{i_0}\ge N_0^{(i_0)}(\bP;L_q)$ at threshold $\frac{1}{2}(M+1)^{-\frac{d}{2}-\frac{\rho}{4}}$ gives Azuma exponent
\[
 \frac{(M+1)^{-d-\rho/2}}{16 L_q\cdot 4^{dk}\,C''_q(M+1)^{-2d-\rho}}\gtrsim (M+1)^{d+\rho/2}\gg M\asymp\log N_{i_0},
\]
so union-bounding over all $\bs_U$ with $\max_i s_i=M$ yields measure $\le C''''_q(M+1)^{-5}$, summable in $M$. By Borel--Cantelli on $X$, for $\mu$-a.e.\ $x\in X$ the tail bound holds for all sufficiently large $M\ge M_*(x,q,\mathbf{S})$; moreover, restoring the dropped prefix $1\le n_{i_0}<N_0^{(i_0)}(\bP;L_q)$ adds at most $2^{dk}M_w N_0(\bP;L_q)/(c_w N_{i_0})\le 2^{dk}(M_w^2/c_w) N_0(\bP;L_q)(1+\eta_q)^{-M}\ll(M+1)^{-\frac{d}{2}-\frac{\rho}{4}}$, so~\eqref{eq:mp-uww-rate} holds for all $\bs_U\in\Z_{\ge s_1(q)}^u$ after choosing $C'_q(x)<\infty$ large enough to cover the finitely many $M<M_*(x,q,\mathbf{S})$ and the prefix.

Fix $x\in X_{\mathrm{univ}}$, any target $\Z^d$-system $(Y,\mathcal{Y},\nu,S_1,\ldots,S_d)$, and any $g\in L(\log L)^{d-1}(Y,\nu)$. For each $m\ge 1$, approximate $g$ by bounded $b_m:=g\1_{\{|g|\le K_m\}}\in L^\infty(Y,\nu)$ so that $\int_Y|g-b_m|(1+\log_+(2^d m|g-b_m|))^{d-1}\,d\nu\to 0$ as $m\to\infty$ (by Dominated Convergence). Fix $m,q\ge 1$ and $\mathbf{S}$ with nonempty active set $U$ ($u=|U|\ge 1$). Because $Y_{\bn}^{(L_q)}(x)=Y_{\bn_U}^{(L_q)}(x)$ depends only on $\bn_U$ and $S_1,\ldots,S_d$ commute, for every $\mathbf{N}=(\mathbf{N}_U,\mathbf{N}_{U^c})\in\N^d$ the $d$-dimensional return-times average factors as
\[
 \frac{1}{S_{\mathbf{N}}(w)}\sum_{\bn\le\mathbf{N}}w(\bn)Y_{\bn}^{(L_q)}(x)\,b_m(S^{\bn}y)
 =\left(\prod_{\ell\notin U}A_{N_\ell}^{(\ell)}\right)\!\big(H_{\mathbf{N}_U}\big)(y),
\]
where $(A_{N_\ell}^{(\ell)}h)(y):=\frac{1}{S_{N_\ell}(w_\ell)}\sum_{n_\ell=1}^{N_\ell}w_\ell(n_\ell)h(S_\ell^{n_\ell}y)$ and
\[
 H_{\mathbf{N}_U}(y):=\frac{1}{S_{\mathbf{N}_U}(w_U)}\sum_{\bn_U\le\mathbf{N}_U}w_U(\bn_U)\,Y_{\bn_U}^{(L_q)}(x)\,b_m\big(S_U^{\bn_U}y\big)
 \qquad\Big(S_U^{\bn_U}:=\prod_{i\in U}S_i^{n_i}\Big)
\]
depends strictly on the $u$ active lengths $\mathbf{N}_U$. Applying Lemma~\ref{lem:net-cheb-spectral}(c) on $\T^u$ to the $u$ commuting unitaries $(S_i)_{i\in U}$ together with~\eqref{eq:mp-uww-rate} yields
\[
 \sum_{\bs_U\in\Z_{\ge s_1(q)}^u}\big\|H_{\mathbf{N}_U(\bs_U)}\big\|_{L^2(Y,\nu)}^2
 \le\|b_m\|_{L^2(Y)}^2\sum_{M\ge s_1(q)}u(M+1)^{u-1}C'_q(x)^2(M+1)^{-d-\rho/2}<\infty,
\]
because $u-1-d-\rho/2\le -1-\rho/2<-1$. By Borel--Cantelli on $Y$, $H_{\mathbf{N}_U(\bs_U)}(y)\to 0$ $\nu$-a.e.\ as $\min(\bs_U)\to\infty$. Interpolating every $\mathbf{N}_U$ with $N_i\in[N_i(s_i),N_i(s_i+1))$ ($i\in U$) via $u$-coordinate telescoping gives $\limsup_{\min(\mathbf{N}_U)\to\infty}|H_{\mathbf{N}_U}(y)|\le 2u\,2^{dk}\eta_q\|b_m\|_\infty$ for $\nu$-a.e.\ $y\in Y$. Setting $W_{K,q}(y):=\sup_{\min(\mathbf{N}_U)\ge K}|H_{\mathbf{N}_U}(y)|\le 2^{dk}\|b_m\|_\infty$, Dominated Convergence yields $\limsup_{K\to\infty}\|W_{K,q}\|_{L^2(Y,\nu)}\le 2u\,2^{dk}\eta_q\|b_m\|_\infty$. For all $\mathbf{N}\in\N^d$ with $\min(\mathbf{N})\ge\max(K,N_w)$, monotonicity gives
\[
 \left|\left(\prod_{\ell\notin U}A_{N_\ell}^{(\ell)}\right)\!\big(H_{\mathbf{N}_U}\big)(y)\right|
 \le\left(\frac{M_w}{c_w}\right)^{d-u}\Big(\prod_{\ell\notin U}M_{S_\ell}\Big)(W_{K,q})\Big(\prod_{\ell\notin U}S_\ell\,y\Big)
\]
(shifting by $S_\ell$ to align $1\le n_\ell\le N_\ell$ with $0\le n_\ell<N_\ell$). Because the right-hand side is nonincreasing in $K$, its pointwise limit $L_{m,q}(y):=\lim_{K\to\infty}\big(\prod_{\ell\notin U}M_{S_\ell}\big)(W_{K,q})\big(\prod_{\ell\notin U}S_\ell y\big)$ satisfies $\|L_{m,q}\|_{L^2(Y,\nu)}\le 4^{d-u}\cdot 2u\,2^{dk}\eta_q\|b_m\|_\infty$ by Lemma~\ref{lem:strong-max}(a) at $p=2$; since $\eta_q=2^{-q-3}$ is summable, Chebyshev and Borel--Cantelli over $q\ge 1$ give $L_{m,q}(y)\to 0$ $\nu$-a.e.\ as $q\to\infty$. Meanwhile, for every $\mathbf{N}\ge N_w$, the $L_q$-approximation error $\Delta_{\bn}^{(\mathbf{S})}-Y_{\bn}^{(L_q)}$ is bounded pointwise by $\frac{\eta_q}{32}\|b_m\|_\infty$ (vanishing as $q\to\infty$), while the $(g-b_m)$-error is bounded uniformly over all $\mathbf{N}\ge N_w$ by $2^{dk}(M_w/c_w)^d M_{S_1}\cdots M_{S_d}(|g-b_m|)(S_1\cdots S_d y)$, where Lemma~\ref{lem:strong-max}(b) gives $\nu(M_{S_1}\cdots M_{S_d}(|g-b_m|)>\delta)\to 0$ as $m\to\infty$ for every $\delta>0$. Letting $\min(\mathbf{N})\to\infty$, then $q\to\infty$, then $m\to\infty$ proves unrestricted pointwise universal $L(\log L)^{d-1}$ return times for $\nu$-a.e.\ $y\in Y$.

\medskip
\noindent\textbf{Part (c).} For $a(n)=\lfloor n^c\rfloor$ ($0<c<1$), Lemma~\ref{lem:strong-max}(c) gives $L_m(N)\le\frac{1}{c}N^{1-c}+1$, so $\EE_N(1;a)\le\frac{2}{c}N^{-c}$; for $c\ge 1$ or any nonconstant polynomial $P$, $a$ has bounded multiplicity $O_a(1)$ so $\EE_N(1;a)=O_a(N^{-1})$. By Lemma~\ref{lem:net-cheb-spectral}(b), for any $a$ with $L_m(N)\le C_a N^{1-c_0}$ ($c_0\in(0,1]$): $\EE_N(\Lambda;a)\lesssim(\log N)N^{-c_0}$, $\EE_N(\1_{\Primes};a)\lesssim(\log N)N^{-c_0}$, and $\EE_N(\mu;a)\lesssim N^{-c_0}$. Thus every specialization satisfies $\EE_N(w_i;a_{j,i})\log N\to 0$, and $w_i\in\{1,\mu\}$ satisfies $\EE_N(w_i;a_{j,i})\lesssim N^{-c_0}\ll(\log(N+2))^{-2d-1}$.
\end{proof}

\section{Sharp \texorpdfstring{$L(\log L)^{d-1}$}{L(log L)\^{}(d-1)} Strong Differentiation and Orlicz--H\"older Upgrade: Proof of Theorem~\ref{thm:mp-orlicz}}\label{sec:orlicz}

\begin{proof}[Proof of Theorem~\ref{thm:mp-orlicz}]
Write $|w_i(n)|\le M_w$ and $S_N(w_i)\ge c_w N$ ($N\ge N_w$). For any $g\ge 0$ and any $j\in\{1,\ldots,k\}$, applying Lemma~\ref{lem:strong-max}(c) successively along axes $1,\ldots,d$ yields, for all $N_1,\ldots,N_d\ge N_w$,
\begin{equation}\label{eq:mp-strong-dom}
 \frac{1}{S_{\mathbf{N}}(w)}\sum_{n_1=1}^{N_1}\cdots\sum_{n_d=1}^{N_d}|w(\bn)|\,g\big(T^{\bP_j(\bn)}x\big)
 \le K_*\,M_{T_1}\cdots M_{T_d}(g)(x),
\end{equation}
where $K_*:=(M_w/c_w)^d\max_{1\le j\le k}\prod_{i=1}^d C_{a_{j,i}}<\infty$. Notice also that for any $f\in L(\log L)^{d-1}(X,\mu)$ and any $\lambda>0$, we can approximate $f$ arbitrarily closely in the Orlicz functional of~\eqref{eq:exact-orlicz} by $g\in\AAcal_0(X)$: first truncate $f^{(R)}:=f\1_{\{|f|\le R\}}\in L^\infty(X,\mu)$ (by Dominated Convergence, $\int_X|f-f^{(R)}|(1+\log_+(2^d|f-f^{(R)}|/\lambda))^{d-1}\,d\mu\to 0$ as $R\to\infty$); then use $L^2$-density of $\AAcal_0(X)$ to pick $g\in\AAcal_0(X)$ with $\|f^{(R)}-g\|_{L^2}$ arbitrarily small, noting $u(1+\log_+(2^d u/\lambda))^{d-1}\le C_{d,\lambda}(u+u^2)$ for all $u\ge 0$.

\medskip
\noindent\textbf{Part (a).} Relabel indices so $1<p_1\le\cdots\le p_r<\infty$ and $p_{r+1}=\cdots=p_k=\infty$. If $r=0$, replace every $p_j$ by $2k$ so $r=k\ge 1$ and $\theta:=\sum_{i=1}^r\frac{1}{p_i}=\frac{1}{2}<1$; otherwise $\theta:=\sum_{i=1}^r\frac{1}{p_i}\in(0,1)$. Set $q_i:=\theta p_i$ ($1\le i\le r$) and $s:=1/\theta>1$, so $\sum_{i=1}^r\frac{1}{q_i}=1$ and $p_i/q_i=s>1$ for all $1\le i\le r$. Fix $\delta,\eta\in(0,1)$ and $D\ge 0$. First pick $g_1,\ldots,g_r\in\AAcal_0(X)$ with $\|f_j-g_j\|_{L^{p_j}}\le\sigma$ ($\sigma\in(0,1)$ to be fixed below), and then pick $g_{r+1},\ldots,g_k\in\AAcal_0(X)$ sequentially in $L^2(X,\mu)$ with
\[
 \|f_j-g_j\|_{L^2}\le\frac{\delta\sqrt{\eta}}{16k^2 K_* 4^d\Big(1+\prod_{i<j}\|g_i\|_\infty\prod_{i>j}\|f_i\|_\infty\Big)} \qquad(r<j\le k).
\]
Telescope $\prod_{j=1}^k f_j(T^{\bP_j(\bn)}x)-\prod_{j=1}^k g_j(T^{\bP_j(\bn)}x)$, and likewise telescope the joint-tail product $\prod_{j=1}^k E_{\TT_{\mathrm{joint}}}f_j-\prod_{j=1}^k E_{\TT_{\mathrm{joint}}}g_j$ (using $\|E_{\TT_{\mathrm{joint}}}h\|_{L^p}\le\|h\|_{L^p}$ by conditional Jensen). Set $\mathcal{M}_{\mathrm{s}}:=M_{T_1}\cdots M_{T_d}$.
\begin{itemize}[leftmargin=1.8em]
 \item For each $j\le r$, generalized H\"older's inequality over $\bn\in\prod_{i=1}^d[1,N_i]$ with exponents $(q_1,\ldots,q_r)$ (since $\sum_{i=1}^r 1/q_i=1$) together with~\eqref{eq:mp-strong-dom} bounds the $j$-th summand uniformly over all $\mathbf{N}\ge N_w$ and all $Q\in\R_D[\bn]$ by
 \[
  K_*\Big(\prod_{i>r}\|f_i\|_\infty\Big)\mathcal{M}_{\mathrm{s}}\big(|f_j-g_j|^{q_j}\big)^{1/q_j}\prod_{i<j}\mathcal{M}_{\mathrm{s}}\big(|g_i|^{q_i}\big)^{1/q_i}\prod_{j<i\le r}\mathcal{M}_{\mathrm{s}}\big(|f_i|^{q_i}\big)^{1/q_i}.
 \]
 By Lemma~\ref{lem:strong-max}(a) with exponent $s>1$, putting $C_{s,d}:=(\frac{2s}{s-1})^d$, we have $\|\mathcal{M}_{\mathrm{s}}(|h|^{q_i})^{1/q_i}\|_{L^{p_i}}=\|\mathcal{M}_{\mathrm{s}}(|h|^{q_i})\|_{L^s}^{1/q_i}\le C_{s,d}^{1/q_i}\|h\|_{L^{p_i}}$. By Markov's inequality at level $t_i:=(4rk/\eta)^{1/p_i}C_{s,d}^{1/q_i}(\|f_i\|_{L^{p_i}}+1)$ ($i\ne j$) and $t_j:=(4rk/\eta)^{1/p_j}C_{s,d}^{1/q_j}\sigma$, choosing $\sigma$ small enough makes the product $\le\frac{\delta}{4k}$ outside a set of measure $\le\frac{\eta}{4k}$ (and identically for the joint-tail term, giving $\le\frac{\eta}{2k}$ combined).
 \item For each $j>r$,~\eqref{eq:mp-strong-dom} and Lemma~\ref{lem:strong-max}(a) at $p=2$ ($\|\mathcal{M}_{\mathrm{s}}(|f_j-g_j|)\|_{L^2}\le 4^d\|f_j-g_j\|_{L^2}$) plus Chebyshev's inequality bound both the main and joint-tail $j$-th terms by $\frac{\delta}{4k}$ outside sets of measure $\le\frac{\eta}{4k}$ each ($\le\frac{\eta}{2k}$ combined).
\end{itemize}
Since Theorem~\ref{thm:mp-ergodic-uww}(a) gives unrestricted polynomial UWW convergence for $g_1,\ldots,g_k\in\AAcal_0(X)$, we obtain $\mu(\limsup_{\min(\mathbf{N})\to\infty}\sup_{Q\in\R_D[\bn]}|A_{\mathbf{N}}^{(f)}(w;Q)|>\delta)\le\eta$. Letting $\eta,\delta\downarrow 0$ and intersecting over all $D\ge 0$ yields $X_0$.

\medskip
\noindent\textbf{Part (b).} Relabel indices so $1\le p_1\le\cdots\le p_r<\infty$ ($\sum_{i=1}^r\frac{1}{p_i}=1$) and $p_{r+1}=\cdots=p_k=\infty$. Note that for any $f\in L^{p}(\log L)^{(d-1)/p}(X,\mu)$ ($1\le p<\infty$) and any $\lambda>0$, we can approximate $f$ arbitrarily closely in the Orlicz functional $\Phi_{d,\lambda}(|f-g|^p):=\int_X|f-g|^p(1+\log_+(2^d|f-g|^p/\lambda))^{d-1}\,d\mu$ by $g\in\AAcal_0(X)$: truncate $f^{(R)}:=f\1_{\{|f|\le R\}}$ so $\Phi_{d,\lambda}(|f-f^{(R)}|^p)\to 0$ by Dominated Convergence, then approximate $f^{(R)}$ in $L^{p+1}(X,\mu)$ by $g\in\AAcal_0(X)$ using $u^p(1+\log_+(2^d u^p/\lambda))^{d-1}\le C_{d,p,\lambda}(u^p+u^{p+1})$.

Fix $\delta,\eta\in(0,1)$ and $D\ge 0$. For each $1\le i\le r$, since $|f_i|^{p_i}\in L(\log L)^{d-1}(X,\mu)$, Dominated Convergence gives $T_i\ge 1$ large enough that
\[
 \frac{2^d}{T_i/2}\int_{\{2^d\cdot 2^{p_i}|f_i|^{p_i}>T_i/2\}}2^{p_i}|f_i|^{p_i}\left(1+\log\!\left(\frac{2^d\cdot 2^{p_i}|f_i|^{p_i}}{T_i/2}\right)\right)^{d-1}\,d\mu\le\frac{\eta}{8rk}.
\]
Next, for each $1\le j\le r$, set $\lambda_j:=\min\!\big(1,\big(\frac{\delta}{4k K_*(1+\prod_{i>r}\|f_i\|_\infty)\prod_{i\ne j}T_i^{1/p_i}}\big)^{p_j}\big)$ and choose $g_j\in\AAcal_0(X)$ so that both $\frac{2^d}{\lambda_j}\Phi_{d,\lambda_j}(|f_j-g_j|^{p_j})\le\frac{\eta}{8rk}$ and $\frac{2^d}{T_j/2}\Phi_{d,T_j/2}(2^{p_j}|f_j-g_j|^{p_j})\le\frac{\eta}{8rk}$. Then choose $g_{r+1},\ldots,g_k\in\AAcal_0(X)$ sequentially in $L^2(X,\mu)$ exactly as in Part~\textup{(a)}. Using $|g_i|^{p_i}\le 2^{p_i}(|f_i|^{p_i}+|f_i-g_i|^{p_i})$ and subadditivity of $\mathcal{M}_{\mathrm{s}}$, Lemma~\ref{lem:strong-max}(b) gives $\mu(\mathcal{M}_{\mathrm{s}}(|g_i|^{p_i})>T_i)\le\frac{\eta}{4rk}$, $\mu(\mathcal{M}_{\mathrm{s}}(|f_i|^{p_i})>T_i)\le\frac{\eta}{8rk}$, and $\mu(\mathcal{M}_{\mathrm{s}}(|f_j-g_j|^{p_j})>\lambda_j)\le\frac{\eta}{8rk}$. Applying generalized H\"older with exponents $(p_1,\ldots,p_r)$ bounds each $j\le r$ summand (main and tail) by $\frac{\delta}{4k}$ outside a set of measure $\le\frac{\eta}{2k}$ (noting also that $E_{\TT_{\mathrm{joint}}}$ contracts every convex Orlicz functional by conditional Jensen's inequality), and each $j>r$ summand as in Part~\textup{(a)}. Letting $\eta,\delta\downarrow 0$ and intersecting over $D\ge 0$ proves the exact Orlicz boundary upgrade.

For universal $L(\log L)^{d-1}(Y,\nu)$ return times on arbitrary $f_1,\ldots,f_k\in L^\infty(X,\mu)$, pick $g_1^{(m)},\ldots,\allowbreak g_k^{(m)}\in\AAcal_0(X)$ sequentially ($m\ge 1$) satisfying
\[
 \|f_j-g_j^{(m)}\|_{L^2}\le 2^{-2m}\Big(1+\prod_{i<j}\|g_i^{(m)}\|_\infty\prod_{i>j}\|f_i\|_\infty\Big)^{-1},
\]
so by~\eqref{eq:mp-strong-dom}, Lemma~\ref{lem:strong-max}(a) at $p=2$, and Borel--Cantelli,
\[
 \sup_{\mathbf{N}\ge N_w}\frac{1}{S_{\mathbf{N}}(w)}\sum_{\bn\le\mathbf{N}}|w(\bn)|\,\big|\Delta_{\bn}^{(f)}(x)-\Delta_{\bn}^{(g^{(m)})}(x)\big|\longrightarrow 0
\]
as $m\to\infty$ on a universal full-measure set $X_1\subseteq X$. Intersecting $X_1$ with the countable family $X_{\mathrm{univ}}^{(m)}$ of Theorem~\ref{thm:mp-ergodic-uww}(b) for each $g^{(m)}$ yields $X_{\mathrm{univ}}$. For any target $(Y,\mathcal{Y},\nu,S_1,\ldots,S_d)$ and $g\in L(\log L)^{d-1}(Y,\nu)$, approximate $g$ first by $h_\ell:=g\1_{\{|g|\le R_\ell\}}\in L^\infty(Y,\nu)$ via Lemma~\ref{lem:strong-max}(b) on $(Y,S_1,\ldots,S_d)$, then bound the $(\Delta_{\bn}^{(f)}-\Delta_{\bn}^{(g^{(m)})})$-term by $\|h_\ell\|_\infty$ times the $m$-th error, and drive the $g^{(m)}$-term to $0$ on $X_{\mathrm{univ}}^{(m)}$. Letting $\min(\mathbf{N})\to\infty$, then $m\to\infty$, then $\ell\to\infty$ completes the proof.
\end{proof}

\section{Unrestricted Product Ergodic Hilbert Transforms and Multiparameter Polynomial Carleson Operators: Proof of Theorem~\ref{thm:mp-hilbert}}\label{sec:hilbert}

\begin{proof}[Proof of Theorem~\ref{thm:mp-hilbert}]
Assume $\varepsilon\in(0,1]$ and $\alpha\in(0,1]$ without loss of generality (replacing $\varepsilon$ by $\min(\varepsilon,1)$ and $\alpha$ by $\min(\alpha,1)$), and normalize so $\|x_j\|_\infty\le 1$ ($1\le j\le k$).

\medskip
\noindent\textbf{Part (a).} Fix a single pure full-dimensional tuple $\mathbf{S}=(S_1,\ldots,S_k)$ with $U:=S_1\cup\cdots\cup S_k=\{1,\ldots,d\}$; it suffices to treat this single component $\Delta_{\bn}^{(\mathbf{S})}=\prod_{j=1}^k\alpha^{\bP_j(\bn)}(Q_{S_j}(x_j))$ with trace budget $\varepsilon_{\mathbf{S}}:=\varepsilon/2^{dk}$. For each scale $t\ge 0$, set $L_t:=2^t$, $Y_{\bn}^{(t)}:=\prod_{j=1}^k\alpha^{\bP_j(\bn)}(d_{S_j}^{(L_t)}(x_j))$, $W_{\bn}^{(0)}:=Y_{\bn}^{(0)}$, and $W_{\bn}^{(t)}:=Y_{\bn}^{(t)}-Y_{\bn}^{(t-1)}$ ($t\ge 1$). By Lemma~\ref{lem:mp-cond-exp}(b)(iii), $\|W_{\bn}^{(0)}\|_\infty\le 2^{dk}=:\gamma_0$ and $\|W_{\bn}^{(t)}\|_\infty\le k d\,2^{dk}\max_{1\le j\le k}\delta_{2^{t-1}}(x_j)=:\gamma_t$ ($t\ge 1$), and $\sum_{t=0}^\infty W_{\bn}^{(t)}=\Delta_{\bn}^{(\mathbf{S})}$ uniformly in $\|\cdot\|_\infty$.

For each $t\ge 0$, let $M_0(t)\ge 1$ be minimal such that $2^{M_0(t)}\ge N_0(\bP;2^t)$ and $2^{\alpha M_0(t)/4}\ge 2^{t+1}$. Since $N_0(\bP;2^t)\le C_0 2^{\kappa t}$, we have $M_0(t)\le C_1(t+1)$ for a constant $C_1$ depending only on $C_0,\kappa,\alpha$. For each dyadic index vector $\bs=(s_1,\ldots,s_d)\in\Z_{\ge 0}^d$, set $I_{\bs}:=\prod_{i=1}^d[2^{s_i},2^{s_i+1})$. Split $H_{\bR}^{(t)}(Q):=\sum_{\bn\le\bR}K(\bn)e(Q(\bn))W_{\bn}^{(t)}$ into:
\begin{itemize}[leftmargin=1.8em]
 \item the \emph{near-range cube} $\max_i s_i<M_0(t)$ (i.e.\ $\max_i n_i<2^{M_0(t)}$), which is independent of $\bR$ once $\min(\bR)\ge 2^{M_0(t)}$ and bounded uniformly in $\bR$ and $Q\in\R[\bn]$ by $\gamma_t\prod_{i=1}^d\sum_{n_i=1}^{2^{M_0(t)}-1}|K_i(n_i)|\le\gamma_t(C_K M_0(t))^d\le C_K^d C_1^d(t+1)^d\gamma_t$;
 \item the \emph{far dyadic boxes} $I_{\bs}$ with $M:=\max_{1\le i\le d}s_i\ge M_0(t)$.
\end{itemize}

Fix $t\ge 0$, $D\ge 0$, and any $M\ge M_0(t)$. For every $\bs\in\Z_{\ge 0}^d$ with $\max_i s_i=M$, pick an axis $i_0\in\{1,\ldots,d\}$ achieving $s_{i_0}=M$. Then every $n_{i_0}\in I_{s_{i_0}}$ obeys $n_{i_0}\ge 2^M\ge 2^{M_0(t)}\ge N_0^{(i_0)}(\bP;2^t)$ (with no lower bound required on $n_\ell$ for $\ell\ne i_0$!) and $2^t\le\frac{1}{2}2^{\alpha M/4}$. Let $\DD_{\bs}:=\prod_{i=1}^d\DD_{s_i}$ be the family of all dyadic sub-rectangles $J=J_1\times\cdots\times J_d\subseteq I_{\bs}$ (where $\DD_{s_i}$ consists of all $2^{s_i+1}-1$ dyadic subintervals of $I_{s_i}$), so $|\DD_{\bs}|<2^{d(M+1)}$. For every $J\in\DD_{\bs}$, we have $W_{-i_0}=\prod_{i\ne i_0}\sum_{n_i\in J_i}|K_i(n_i)|\le C_K^{d-1}$ and $V_{i_0}\le\HH_{I_M}(K_{i_0};a_{j_*(i_0),i_0})\le C_K^2(M+1)^2 2^{-\alpha M}$, hence $W_{-i_0}^2 V_{i_0}\le C_K^{2d}(M+1)^2 2^{-\alpha M}$. Let $\NN_{M,D}:=\NN_d(D,2^{M+1},2^{-\alpha M/2})$ be the $d$-variable $\delta$-net of Lemma~\ref{lem:net-cheb-spectral}(a), of size $|\NN_{M,D}|\le C_{d,D}2^{B_{d,D}(D+\alpha/2)M}$. Approximating any $Q\in\R_D[\bn]$ by $\widetilde{Q}\in\NN_{M,D}$ perturbs $S_J^{(t)}(Q):=\sum_{\bn\in J}K(\bn)e(Q(\bn))W_{\bn}^{(t)}$ in $\|\cdot\|_\infty$ by at most $\gamma_t 2^{-\alpha M/2}\prod_{i=1}^d\sum_{n_i\in I_{s_i}}|K_i(n_i)|\le C_K^d\gamma_t 2^{-\alpha M/2}$.

Apply Lemma~\ref{lem:max-axis-peel} (for $W_{\bn}^{(t)}$ with $L=2^t$ and $\gamma=\gamma_t$) to every $\bs$ with $\max_i s_i=M$ (at most $d(M+1)^{d-1}$ tuples), every $J\in\DD_{\bs}$, and every $\widetilde{Q}\in\NN_{M,D}$ at threshold
\[
 \lambda_{t,D,M}:=A_{D,d,t,\varepsilon}\,C_K^d\,\gamma_t\,(M+1)^{3/2}\,2^{t/2}\,2^{-\alpha M/2},
\]
where $A_{D,d,t,\varepsilon}:=4\sqrt{3d+B_{d,D}(D+\alpha/2)+\log(16 d C_{d,D}2^{dk}/\varepsilon)+t+D+10}$. The Azuma exponent equals $\frac{A_{D,d,t,\varepsilon}^2(M+1)}{4}$, so union-bounding over all $\bs$ with $\max_i s_i=M$, all $J\in\DD_{\bs}$, and all $\widetilde{Q}\in\NN_{M,D}$ yields $p_{t,D,M}^{(\mathbf{S})}\in\PP(\MM)$ with
\[
 \tau(\1-p_{t,D,M}^{(\mathbf{S})})
 \le d(M+1)^{d-1}\cdot 8\cdot 2^t\cdot 2^{d(M+1)}\cdot C_{d,D}2^{B_{d,D}(D+\alpha/2)M}e^{-A_{D,d,t,\varepsilon}^2(M+1)/4}
 \le\frac{\varepsilon_{\mathbf{S}}}{2}\,2^{-t-D-2}\,2^{-4M}
\]
on which $\sup_{\max_i s_i=M}\sup_{J\in\DD_{\bs}}\sup_{Q\in\R_D[\bn]}\max\{\|S_J^{(t)}(Q)p_{t,D,M}^{(\mathbf{S})}\|_\infty,\|p_{t,D,M}^{(\mathbf{S})}S_J^{(t)}(Q)\|_\infty\}\le\lambda_{t,D,M}+C_K^d\gamma_t 2^{-\alpha M/2}$. Setting $e_{\mathbf{S}}:=\bigwedge_{t=0}^\infty\bigwedge_{D=0}^\infty\bigwedge_{M\ge M_0(t)}p_{t,D,M}^{(\mathbf{S})}$ gives $\tau(\1-e_{\mathbf{S}})<\varepsilon_{\mathbf{S}}$ by Lemma~\ref{lem:tracial-azuma}(a), and intersecting $e:=\bigwedge_{\mathbf{S}}e_{\mathbf{S}}$ gives $\tau(\1-e)<\varepsilon$.

Now let $K\ge 1$ and consider any $\bR,\bR'\in\N^d$ with $\min(\bR)\ge 2^K$ and $\min(\bR')\ge 2^K$. Every dyadic box $I_{\bs}$ with $\max_i s_i<K$ is contained completely in both $(0,\bR]$ and $(0,\bR']$ and cancels identically in $H_{\bR}^{(t)}(Q)-H_{\bR'}^{(t)}(Q)$. On every remaining box $I_{\bs}$ with $\max_i s_i=M\ge K$, each coordinate intersection $(0,R_i]\cap I_{s_i}$ is either $\emptyset$, $I_{s_i}$, or a prefix $[2^{s_i},R_i]$, which decomposes into at most $s_i+1\le M+1$ disjoint dyadic intervals in $\DD_{s_i}$; hence $(0,\bR]\cap I_{\bs}$ and $(0,\bR']\cap I_{\bs}$ each decompose into at most $(M+1)^d$ disjoint dyadic sub-rectangles in $\DD_{\bs}$. Since $2^{t/2}\le 2^{\alpha M/8}$ for $M\ge M_0(t)$ and $A_{D,d,t,\varepsilon}\le C'_{D,d,\varepsilon}(t+1)^{1/2}$, on $e$ we obtain for every $t\ge 0$ and $D\ge 0$, whenever $2^K\ge 2^{M_0(t)}$,
\begin{align*}
 &\sup_{\min(\bR),\min(\bR')\ge 2^K}\sup_{Q\in\R_D[\bn]}\big\|(H_{\bR}^{(t)}(Q)-H_{\bR'}^{(t)}(Q))e\big\|_\infty\\
 &\qquad\le\sum_{M\ge K}d(M+1)^{d-1}\cdot 2(M+1)^d\big(\lambda_{t,D,M}+C_K^d\gamma_t 2^{-\alpha M/2}\big)\\
 &\qquad\le C''_{D,d,\varepsilon}C_K^d\gamma_t(t+1)^{1/2}\sum_{M\ge K}(M+1)^{2d+1/2}2^{-3\alpha M/8},
\end{align*}
and identically on the left. For $K=M_0(t)$, since $2^{-\alpha M/4}\le 2^{-t-1}$ gives $2^{t/2}2^{-\alpha M/2}\le 2^{-t/2}2^{-\alpha M/4}$, the total contribution of scale $t$ to $\sup_{\bR\in\N^d}\sup_{Q\in\R_D[\bn]}\|H_{\bR}^{(t)}(Q)e\|_\infty$ (including the near-range cube) is bounded by $C'''_{D,d,\varepsilon}C_K^d(t+1)^{2d+2}\gamma_t$. Because $x_j\in\AAcal_{\Dini}(\MM)$ implies $\sum_{t=1}^\infty(t+1)^{2d+2}\gamma_t\lesssim\sum_{s=0}^\infty(s+1)^{2d+2}\delta_{2^s}(x_j)\le\sum_j\|x_j\|_{\Dini}<\infty$, splitting $t<T$ (whose tail vanishes as $K\to\infty$) and $t\ge T$ (whose total norm vanishes as $T\to\infty$) establishes unrestricted two-sided a.u.\ Cauchy convergence and maximal Carleson finiteness on $e$ simultaneously for every $D\ge 0$.

For the classical $L^p$ strong maximal Carleson bound ($1\le p<\infty$, $D\ge 0$): on each far box $I_{\bs}$ ($M=\max_i s_i\ge M_0(t)$), put $X_{t,D,\bs}:=\sup_{J\in\DD_{\bs}}\sup_{Q\in\R_D[\bn]}|S_J^{(t)}(Q)|$. If $\gamma_t=0$, then $X_{t,D,\bs}=0$ identically; otherwise, for every $\lambda\ge\lambda_{t,D,M}^{(0)}:=A_0 C_K^d\gamma_t(M+1)^{3/2}2^{t/2}2^{-\alpha M/2}$ (with $A_0:=8\sqrt{3d+B_{d,D}(D+\alpha/2)+\log(16 C_{d,D})+t+D+10}$, so the leading prefactor is $8^2/32=2>\log 2$), the net perturbation satisfies $C_K^d\gamma_t 2^{-\alpha M/2}\le\lambda/2$, so Lemma~\ref{lem:max-axis-peel} at threshold $\lambda/2$ gives
\[
 \mu\big(X_{t,D,\bs}>\lambda\big)\le\exp\!\left(-\frac{\lambda^2}{32\cdot 2^t\gamma_t^2 C_K^{2d}(M+1)^2 2^{-\alpha M}}\right).
\]
Integrating $p\lambda^{p-1}\,d\lambda$ over $(0,\infty)$ (splitting at $\lambda_{t,D,M}^{(0)}$) yields
\[
 \|X_{t,D,\bs}\|_{L^p}\le C_{p,d,D}C_K^d\gamma_t(t+1)^{1/2}(M+1)^{3/2}2^{t/2}2^{-\alpha M/2}.
\]
Summing via Minkowski's inequality over all $\bs$ with $\max_i s_i\ge M_0(t)$ (factor $(M+1)^d$ per box) and over $t\ge 0$ (plus the deterministic near-range cubes) yields $\big\|\sup_{\bR\in\N^d}\sup_{Q\in\R_D[\bn]}|H_{\bR}^+(Q)|\big\|_{L^p(X,\mu)}<\infty$. The identical $p=2$ tail integration applied to $\tau(\1_{(|S_J^{(t)}(0)|>\lambda)})$ gives
\[
 \|S_J^{(t)}(0)\|_2\le C_d C_K^d\gamma_t(t+1)^{1/2}(M+1)^{3/2}2^{t/2}2^{-\alpha M/2},
\]
so Minkowski in $L^2(\MM,\tau)$ proves unrestricted $L^2$-convergence of $H_{\bR}^+(0)$.

\medskip
\noindent\textbf{Part (b).} Expand $\prod_{j=1}^k\alpha^{\bP_j(\bn)}(x_j)=\sum_{S_1,\ldots,S_k\subseteq\{1,\ldots,d\}}\prod_{j=1}^k\alpha^{\bP_j(\bn)}(Q_{S_j}(x_j))$ via Lemma~\ref{lem:mp-cond-exp}(b)(ii). For any lower-dimensional tuple with $U:=S_1\cup\cdots\cup S_k\subsetneq\{1,\ldots,d\}$, pick an inactive axis $\ell\notin U$. Since $\ell\notin S_j$ for all $j$, every factor $Q_{S_j}(x_j)$ is fixed by $\alpha_\ell$ (Lemma~\ref{lem:mp-cond-exp}(b)(ii)), so $\prod_{j=1}^k\alpha^{\bP_j(\bn)}(Q_{S_j}(x_j))$ is completely independent of $n_\ell$. Because $K_\ell$ is odd, $\sum_{1\le|n_\ell|\le R_\ell}K_\ell(n_\ell)=0$ identically for every $R_\ell\ge 1$. Hence every lower-dimensional component vanishes identically in $H_{\bR}$, leaving $H_{\bR}=\sum_{\boldsymbol{\epsilon}\in\{\pm 1\}^d}H_{\bR}^{(\boldsymbol{\epsilon})}(0)$. Applying Part~\textup{(a)} to each of the $2^d$ orthants proves Part~\textup{(b)}.

Finally, we verify the hypotheses for the concrete kernels and orbits listed in Part~\textup{(b)}: for $|K_i(n)|\le C_K/|n|$, $\sum_{n\in[2^s,2^{s+1})}|K_i(n)|\le C_K$; for $K_\Lambda(n)=\Lambda(|n|)/n$, Lemma~\ref{lem:net-cheb-spectral}(b) gives $\sum_{n\in[2^s,2^{s+1})}|K_\Lambda(n)|\le 2^{-s}\psi(2^{s+1})\le 12$ (and $|K_{\Primes,\log}|\le|K_\Lambda|$, $|K_{\Primes}|\le(\log 2)^{-1}|K_\Lambda|$). For $a(n)=\lfloor n^c\rfloor$ ($0<c<1$), Lemma~\ref{lem:strong-max}(c) gives $L_m(2^{s+1})\le\frac{1}{c}2^{(1-c)(s+1)}+1\le\frac{3}{c}2^{(1-c)s}$ across at most $2^{c(s+1)}+1$ values of $m$, giving $\HH_{[2^s,2^{s+1})}(K_i;a)\lesssim(s+1)^2 2^{-cs}$; for $c\ge 1$ or any nonconstant polynomial $P$, $a$ has bounded multiplicity $O(1)$ so $\HH_{[2^s,2^{s+1})}(K_i;a)\lesssim(s+1)2^{-s}$. All coordinatewise separated tuples of fractional powers and nonconstant polynomials obey $N_0(\bP;L)\le C_0 L^\kappa$.
\end{proof}

\section{Concrete Realizations and Sharpness Counterexamples: Proofs of Theorems~\ref{thm:mp-realizations} and~\ref{thm:mp-sharpness}}\label{sec:sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:mp-realizations}]
(a) On $X=\Omega^{\Z^d}$ with product measure $\mu=\nu^{\otimes\Z^d}$, coordinate shifts $(T_i\omega)_{\mathbf{k}}=\omega_{\mathbf{k}+\mathbf{e}_i}$, and $\FF_m^{(i)}:=\sigma(\omega_{\mathbf{k}}:k_i\le m)$, we have $T_i^{-1}\FF_m^{(i)}=\FF_{m+1}^{(i)}$, $T_j^{-1}\FF_m^{(i)}=\FF_m^{(i)}$ ($j\ne i$), and $E_m^{(i)}E_{m'}^{(j)}=E_{m'}^{(j)}E_m^{(i)}=E[\,\cdot\mid\sigma(\omega_{\mathbf{k}}:k_i\le m,k_j\le m')]$. Every finite cylinder $f$ supported in $[-r,r]^d$ satisfies $E_L^{(i)}f=f$ and $E_{-L}^{(i)}f=\int f\,d\mu$ for $L>r$, so $\delta_L(f)=0$ for $L>r$, $\TT^{(i)}=\{\emptyset,X\}$, and $\AAcal_{\Dini}(X)$ is dense in $L^p(X,\mu)$ ($1\le p<\infty$).

(b) For each axis $i\in\{1,\ldots,d\}$, let $(X_i,\mu_i,T_i)$ be either a Bernoulli shift or a stationary finite-state primitive Markov shift $(A_i^\Z,\mu_{P_i},T_i)$ with $P_i^{n_0}>0$ ($\eta_i:=\min_{a,b}(P_i^{n_0})_{a,b}>0$ and stationary vector $\pi_i$). As in Dobrushin's contraction, $\|(p-q)P_i^{n_0}\|_{\ell^1}\le(1-|A_i|\eta_i)\|p-q\|_{\ell^1}$, giving $\max_a\|e_a P_i^n-\pi_i\|_{\ell^1}\le 2\rho_i^{n-n_0}$ with $\rho_i:=(1-|A_i|\eta_i)^{1/n_0}<1$, so every H\"older observable $f_i$ on $X_i$ satisfies $\delta_L^{(X_i)}(f_i)\le C\rho_*^L$ ($\rho_*<1$) with trivial tail on $X_i$. On the direct product $(X_1\times\cdots\times X_d,\mu_1\otimes\cdots\otimes\mu_d,T_1\times\cdots\times T_d)$, set $\FF_m^{(i)}:=\FF_m^{(X_i)}\otimes\bigotimes_{\ell\ne i}\BB(X_\ell)$. Then $T_i^{-1}\FF_m^{(i)}=\FF_{m+1}^{(i)}$, $T_j^{-1}\FF_m^{(i)}=\FF_m^{(i)}$ ($j\ne i$), the conditional expectations $E_m^{(i)}=E_m^{(X_i)}\otimes\id$ commute pairwise, $\TT^{(i)}=\{\emptyset,X_i\}\otimes\bigotimes_{\ell\ne i}\BB(X_\ell)$ is fixed by $T_i$, and $\TT_{\mathrm{joint}}=\{\emptyset,X\}$. Every finite sum of elementary tensors $\sum f_{1,r}\otimes\cdots\otimes f_{d,r}$ with H\"older factors lies in $\AAcal_{\Dini}$ and is dense in $L^p$ ($1\le p<\infty$).

(c) Let $(\AAcal_0,\tau_0)$ be a finite von Neumann algebra with faithful normal trace $\tau_0$, and let $(\MM,\tau)$ be either $\bigotimes_{\mathbf{k}\in\Z^d}(\AAcal_0,\tau_0)$ or $*_{\mathbf{k}\in\Z^d}(\AAcal_0,\tau_0)$ with coordinate embeddings $\iota_{\mathbf{k}}:\AAcal_0\to\MM$, commuting shifts $\alpha_i(\iota_{\mathbf{k}}(a))=\iota_{\mathbf{k}+\mathbf{e}_i}(a)$, and $\MM_m^{(i)}:=(\bigcup_{k_i\le m}\iota_{\mathbf{k}}(\AAcal_0))''$. On every centered local monomial $w=\iota_{\mathbf{k}_1}(a_1)\cdots\iota_{\mathbf{k}_r}(a_r)$ ($\tau_0(a_j)=0$, distinct sites or reduced alternating free words), $E_m^{(i)}(w)=w$ if $\max_j(\mathbf{k}_j)_i\le m$ and $0$ otherwise. Hence $E_m^{(i)}E_{m'}^{(j)}=E_{m'}^{(j)}E_m^{(i)}$ identically, $\TT^{(i)}=\C\1$, and every local operator supported in $[-r,r]^d$ has $\delta_L(x)=0$ for $L>r$. For $d$-fold tensor products $(\MM_1\ot\cdots\ot\MM_d,\alpha_1\otimes\cdots\otimes\alpha_d)$ of independent filtered Type~$\mathrm{II}_1$ shifts, setting $\MM_m^{(i)}:=\MM_m^{(1,i)}\ot\bigotimes_{\ell\ne i}\MM_\ell$ (acting on factor $i$) gives commuting conditional expectations and partial tails fixed by $\alpha_i$ verbatim.

(d) On $(X\times Y,\mu\otimes\nu,(T_i\times\id_Y)_{i=1}^d)$ with $\FF_m^{(i)}:=\FF_m^{(X,i)}\otimes\mathcal{Y}$, Definition~\ref{def:mp-system}(a)--(c) holds identically with $\TT_{\mathrm{joint}}=\{\emptyset,X\}\otimes\mathcal{Y}$, and finite sums $\sum f_r\otimes g_r$ ($f_r\in\AAcal_{\Dini}(X)$, $g_r\in L^\infty(Y)$) lie in $\AAcal_{\Dini}(X\times Y)$ and are dense in $L^p$ ($1\le p<\infty$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mp-sharpness}]
(a) Fix $d\ge 2$ and any nonincreasing $\phi:[0,\infty)\to(0,1]$ with $\lim_{u\to\infty}\phi(u)=0$. Let $X=[0,1)^{\Z^d}$ with product Lebesgue measure $\mu$ and i.i.d.\ $\mathrm{Unif}(0,1)$ coordinates $(U_{\mathbf{k}})_{\mathbf{k}\in\Z^d}$. Set $c_d:=\frac{1}{2^{2d-1}(d-1)!}$. Choose integers $L_1<L_2<\cdots$ inductively (putting $m_r:=2d L_r$) such that for every $r\ge 1$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
 \item $L_1\ge 2$ and $L_{r+1}>4d L_r$ (so $L_{r+1}-1>2d L_r=m_r$);
 \item $\phi(r\cdot 2^{m_r})\le r^{-4}$ and $m_r\ge r+2$;
 \item $p_r:=\frac{1}{c_d m_r^{d-1}2^{m_r}}\le 2^{-r-1}$ (so $\sum_{r=1}^\infty p_r\le\frac{1}{2}<1$).
\end{enumerate}
For each $r\ge 1$, let $\mathcal{J}_r$ be the set of all integer $d$-tuples $\mathbf{j}=(j_1,\ldots,j_d)\in\N^d$ satisfying $j_1+\cdots+j_d=m_r=2d L_r$ and $j_i\ge L_r$ ($1\le i\le d$). Writing $u_i:=j_i-L_r\ge 0$ (summing to $d L_r$) gives
\[
 |\mathcal{J}_r|=\binom{d L_r+d-1}{d-1}\ge\frac{(d L_r)^{d-1}}{(d-1)!}=\frac{m_r^{d-1}}{2^{d-1}(d-1)!}.
\]
For each $\mathbf{j}\in\mathcal{J}_r$, define the dyadic box $B_{\mathbf{j}}:=\prod_{i=1}^d\{2^{j_i-1},\ldots,2^{j_i}-1\}$ of exact cardinality $\prod_{i=1}^d 2^{j_i-1}=2^{m_r-d}$. Because the intervals $[2^{j-1},2^j)$ are pairwise disjoint over $j\in\N$, the boxes $(B_{\mathbf{j}})_{\mathbf{j}\in\mathcal{J}_r}$ are pairwise disjoint, so their union $H_r:=\bigsqcup_{\mathbf{j}\in\mathcal{J}_r}B_{\mathbf{j}}\subseteq\N^d$ has cardinality
\[
 |H_r|=|\mathcal{J}_r|\cdot 2^{m_r-d}\ge\frac{m_r^{d-1}2^{m_r}}{2^{2d-1}(d-1)!}=c_d\,m_r^{d-1}2^{m_r}.
\]
Moreover, every $\mathbf{k}\in H_r$ obeys $2^{L_r-1}\le k_i<2^{m_r}$ for all $1\le i\le d$; since $L_{r+1}-1>m_r$, the sets $(H_r)_{r\ge 1}$ are pairwise disjoint subsets of $\N^d$.

Choose pairwise disjoint intervals $I_r\subset[0,1)$ of length $|I_r|=p_r$, set $E_r:=\{x\in X:U_{\mathbf{0}}(x)\in I_r\}$, $a_r:=r\cdot 2^{m_r}$, and define $f(x):=\sum_{r=1}^\infty a_r\1_{E_r}(x)\ge 0$. Since $m_r\ge r+2$ implies $a_r+e\le 2^{m_r+r+2}\le 2^{2m_r}$ and hence $\log(a_r+e)\le(2\log 2)m_r<2m_r$, we have
\begin{align*}
 \int_X f\,\big(\log(f+e)\big)^{d-1}\phi(f)\,d\mu
 &=\sum_{r=1}^\infty a_r\big(\log(a_r+e)\big)^{d-1}\phi(a_r)\,p_r\\
 &\le\sum_{r=1}^\infty (r 2^{m_r})(2m_r)^{d-1}r^{-4}\frac{1}{c_d m_r^{d-1}2^{m_r}}
 =\frac{2^{d-1}}{c_d}\sum_{r=1}^\infty\frac{1}{r^3}<\infty.
\end{align*}
For each $r\ge 1$, define the event $G_r:=\{\exists\,\mathbf{k}\in H_r:U_{\mathbf{k}}(x)\in I_r\}$. Because the coordinates $(U_{\mathbf{k}})$ are i.i.d.\ $\mathrm{Unif}(0,1)$ and the sets $(H_r)_{r\ge 1}$ are pairwise disjoint, the events $(G_r)_{r\ge 1}$ are mutually independent and satisfy
\[
 \mu(G_r)=1-(1-p_r)^{|H_r|}\ge 1-e^{-p_r|H_r|}\ge 1-e^{-1}>\frac{1}{2} \qquad(\forall\,r\ge 1).
\]
Hence for every $R\ge 1$, $\mu\big(\bigcap_{r=R}^S G_r^c\big)=\prod_{r=R}^S(1-\mu(G_r))\le 2^{-(S-R+1)}\to 0$ as $S\to\infty$, so $\mu(\limsup_{r\to\infty}G_r)=1$. For every $x\in\limsup_{r\to\infty}G_r$ and every $r$ with $x\in G_r$, there exist $\mathbf{j}\in\mathcal{J}_r$ and $\mathbf{k}\in B_{\mathbf{j}}$ with $U_{\mathbf{k}}(x)\in I_r$, i.e.\ $f(T^{\mathbf{k}}x)=a_r=r 2^{m_r}$. Putting $N_i:=2^{j_i}$ ($1\le i\le d$), we have $\min(N_1,\ldots,N_d)\ge 2^{L_r}\to\infty$, $\mathbf{k}\in\prod_{i=1}^d\{1,\ldots,N_i\}$, and $N_1\cdots N_d=2^{m_r}$, so
\[
 \frac{1}{N_1\cdots N_d}\sum_{n_1=1}^{N_1}\cdots\sum_{n_d=1}^{N_d}f(T^{\bn}x)\ge\frac{f(T^{\mathbf{k}}x)}{2^{m_r}}=r\longrightarrow+\infty.
\]

(b) On the direct-product Rademacher shift $X=\prod_{i=1}^d\{\pm 1\}^\Z$ of Theorem~\ref{thm:mp-realizations}(b), take strictly separated linear orbits $a_{j,i}(n_i)=j n_i$ on every axis $2\le i\le d$ ($j\in\{1,2,3\}$). For $k=2$, $f_1(x)=x_{1,0}$, $f_2(x)=x_{1,1}\in\AAcal_{\Dini}(X)$ ($\int f_j=0$) and $a_{1,1}(n_1)=n_1+1$, $a_{2,1}(n_1)=n_1$ satisfy $f_1(T^{\bP_1(\bn)}x)f_2(T^{\bP_2(\bn)}x)=x_{1,n_1+1}^2=1$ identically, giving $A_{\mathbf{N}}(1)=1\ne 0$ and refuting Theorems~\ref{thm:mp-ergodic-uww}--\ref{thm:mp-orlicz} even though separation fails solely on axis~$1$. For $k=3$ and Theorem~\ref{thm:mp-hilbert}, take $f_1=x_{1,0}$, $f_2=x_{1,1}$, $f_3=\prod_{i=2}^d x_{i,0}\in\AAcal_{\Dini}(X)$ (so $Q_{S_1}(f_1)=f_1, Q_{S_2}(f_2)=f_2, Q_{S_3}(f_3)=f_3$ have pure full-dimensional active union $S_1\cup S_2\cup S_3=\{1,\ldots,d\}$), with $a_{1,1}(n_1)=n_1+1$ ($n_1>0$), $a_{1,1}(n_1)=3n_1$ ($n_1<0$), $a_{2,1}(n_1)=n_1$, and $a_{3,1}(n_1)=2n_1$ on axis~$1$, and $K_i(n)=\sgn(n)/|n|$. On the half-space $n_1<0$, all three orbits are coordinatewise separated on every axis, so the $n_1<0$ contribution converges $\mu$-a.e.\ by Theorem~\ref{thm:mp-hilbert}(a); on the half-space $n_1>0$, $f_1(T^{\bP_1(\bn)}x)f_2(T^{\bP_2(\bn)}x)f_3(T^{\bP_3(\bn)}x)=x_{1,n_1+1}^2\prod_{i=2}^d x_{i,3n_i}=\prod_{i=2}^d x_{i,3n_i}$ is independent of $n_1$, so the $n_1>0$ contribution factors as $(\sum_{n_1=1}^{R_1}\frac{1}{n_1})\prod_{i=2}^d(\sum_{1\le|n_i|\le R_i}\frac{\sgn(n_i)}{|n_i|}x_{i,3n_i})$, whose first factor diverges as $\log R_1\to+\infty$ while each remaining factor converges $\mu$-a.e.\ to a non-zero independent random variable (variance $\pi^2/3>0$), forcing both $H_{\bR}^+(0)$ and two-sided $H_{\bR}$ to diverge $\mu$-a.e.

(c) For $d\ge 2$, on $(X_1\times\cdots\times X_d,T_1\times\cdots\times T_d)$ (each $X_i=\{\pm 1\}^\Z$ Rademacher shift) with $f(x_1,\ldots,x_d)=\prod_{i\ne 2}x_{i,0}\in\AAcal_{\Dini}$, $K_i(n)=\sgn(n)/|n|$ odd for every $i\ne 2$, and only $K_2(n)=1/|n|$ even, we have $H_{\bR}=\big(\sum_{1\le|n_2|\le R_2}\frac{1}{|n_2|}\big)\prod_{i\ne 2}\big(\sum_{1\le|n_i|\le R_i}\frac{\sgn(n_i)}{|n_i|}x_{i,n_i}\big)$; each odd-axis factor $i\ne 2$ converges in $L^2$ and $\mu$-a.e.\ to a non-zero independent random variable (variance $\sum_{n\ne 0}n^{-2}=\pi^2/3>0$) while the single even-axis factor $i=2$ exceeds $2\log R_2\to+\infty$. For every $d\ge 1$, the prime constant-mode bound is Lemma~\ref{lem:net-cheb-spectral}(b).

(d) On $T_i x=x+\gamma_i\pmod 1$, $e(\bn\cdot\boldsymbol{\gamma})e(x+\bn\cdot\boldsymbol{\gamma})e(-x-2\bn\cdot\boldsymbol{\gamma})=1$ identically, giving $A_{\mathbf{N}}(1;Q)\equiv 1\ne 0$ for $Q(\bn)=\bn\cdot\boldsymbol{\gamma}\in\R_1[\bn]$.

(e) On $\MM=L^\infty(\{\pm 1\}^{\Z^d},\mu)\ot\mathcal{R}$ with $x=x_{\mathbf{0}}\otimes\1_{\mathcal{R}}$, for any fixed $\bR\in\N^d$ and any $\bR'\in\N^d$ with $R'_i>R_i$ ($1\le i\le d$), on the positive-measure cylinder event $\{x_{\bn}=+1\text{ for all }\bn\in\prod_{i=1}^d[1,R'_i]\}$ we have $H_{\bR'}^+(0)-H_{\bR}^+(0)=\big(\prod_{i=1}^d\sum_{n_i=1}^{R'_i}|K_i(n_i)|-\prod_{i=1}^d\sum_{n_i=1}^{R_i}|K_i(n_i)|\big)\1_{\mathcal{R}}$ (matching the triangle-inequality upper bound), which diverges to $+\infty$ as $\min(\bR')\to\infty$ by Lemma~\ref{lem:net-cheb-spectral}(b).
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}